\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=27mm,bottom=27mm,headheight=16pt,headsep=13pt,footskip=24pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs}

\usepackage{array,booktabs,enumitem,fancyhdr,xcolor}
\definecolor{ink}{RGB}{22,53,76}
\definecolor{refcolor}{RGB}{0,85,91}
\usepackage[unicode,hyperfootnotes=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
 colorlinks,linkcolor=refcolor,citecolor=refcolor,urlcolor=refcolor,
 pdftitle={Seven further summands in a zero-section cokernel for the elementary abelian group of order 27},
 pdfauthor={Rui Hao},pdfsubject={Equivariant stable homotopy theory}]{hyperref}
\hypersetup{pdfdisplaydoctitle=true}
\setlist{leftmargin=*,nosep,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\Sp}{\mathbb S}
\newcommand{\HP}{\mathbb H\mathrm P}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\sm}{\wedge}
\newcommand{\mtr}{\operatorname{tr}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\cof}{\operatorname{cofib}}

\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\ol}{\overline}
\newcommand{\wt}{\widetilde}

\newcommand{\triv}{\mathrm{triv}}
\newcommand{\rank}{\mathrm{rank}}

\newcommand{\infla}{\operatorname{inf}}

\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries Seven further summands in a zero-section\\[5pt] cokernel for \(C_3^3\)\par}
\vspace{11pt}
{\large Rui Hao\par}
\vspace{4pt}
29 December 2026
\end{center}
\begin{abstract}
Let $G=C_3^3$ and let $V$ be its reduced real regular representation.
At the prime $3$, precomposition with the last zero section gives a map
$[S^{4V},S^0]^G_{(3)}\to [S^{3V},S^0]^G_{(3)}$.
We split seven further summands of order three from its cokernel $A$,
extending a previously known splitting of twelve transfer classes.
One summand comes from a genuine stable map of order three with
underlying class $\beta_2^3$. The other six have zero underlying class
and are detected by mapping-cone extensions on cyclic subgroups.
Writing $\sigma$ for the product of the restrictions to the thirteen
lines in $G$, we obtain $A\cong(\mathbb Z/3)^{19}\oplus N_1$ and
$\sigma(A)\cong(\mathbb Z/3)^{13}\oplus\sigma(N_1)$.
The complement $N_1$ remains undetermined.
\end{abstract}

\section*{The lifting problem}
Put \(k=\F_3\), identify \(G\) with the additive group of \(k^3\),
and work in a complete universe. Let \(M_i=[S^{iV},S^0]^G_{(3)}\).
An element of \(M_3\) lifts if it comes from \(M_4\) under the map
\(r\) induced by the last zero section. The two groups have the same
geometric fixed-point degree image \(27\Z_{(3)}\). The degree alone
therefore cannot detect the obstruction to lifting.
How much of the obstruction can be detected on cyclic subgroups?

\medskip\noindent\textbf{Restriction to subgroups.}
The zero section becomes null on every proper subgroup. Restriction
to all lines or to all planes thus gives homomorphisms \(\sigma\)
and \(\rho\) on \(A=\coker r\). We use the degree equality, the
simultaneous retraction onto the two transfer summands, and the
annihilation of \(\ker\rho\) by three from
\cite[Theorem~1.1 and Sections~2 and~8]{Twelve}.
Theorems~\ref{I:thm:lift} and~\ref{II:thm:answer} construct seven more
summands. Together the nineteen summands distinguish at least
\(3^{19}=1\,162\,261\,467\) cosets of maps of degree \(27\).
The argument gives a lower bound and leaves the full lifting problem open.

\clearpage
\markboth{The common retraction}{}
\section*{The common retraction}
The first six-dimensional summand \(S\) of \cite{Twelve} restricts
to zero on all lines. The second, \(S'\), restricts to the tables
\[
 (q(v)y_{\ang{v}})_{[v]},\qquad q\in\operatorname{Sym}^2(G^*),
 \qquad y_L=\mtr_e^L(\beta_2^3).
\]
The projection to \(S'\) factors through the product of the line
restrictions. Fix the simultaneous retraction of \cite[Section~2]{Twelve}
and use its kernel \(A'\) in both parts. Write \(b_0\) for the
uncorrected plane-transfer columns denoted by \(b\) there. Then
\[
 p'=1-s\mathcal L-b'R_1,\qquad b'=(1-s\mathcal L)b_0,\qquad
 A'=\ker\mathcal L\cap\ker R_1=\im p'.
\]
Thus \(A=S\oplus S'\oplus A'\). The underlying map \(\eps\)
vanishes on the first two summands.

\medskip\noindent\textbf{The section.}
Theorem~\ref{I:thm:lift} constructs a single order-three class with
underlying value \(y=\beta_2^3\). Projection to \(A'\) leaves its
underlying value unchanged. Write \(z'=p'[z]\).
Then \(A'=kz'\oplus N\), where \(N=\ker(\eps|_{A'})\).
The argument does not determine the order of an arbitrary earlier lift.

\medskip\noindent\textbf{The six further columns.}
Theorem~\ref{II:thm:answer} splits \(N=n(k^6)\oplus N_1\).
Its detector \(R\) on \(N\) factors through the line restrictions.
The local readings \(E_L\) vanish on the tables from \(S\) and \(S'\).
For the six test lines \(C_i\) and the matrix \(H\) of
Section~\ref{II:sec:split}, put
\[
 e(a)=(E_{C_i}\res_{C_i}^G a)_{i=1}^6,\qquad
 f(a)y=\eps(a).
\]
To eliminate a possible contribution from \(z'\), use
\[
 \widehat R(a)=H^{-1}\big(e(a)-e(z')f(a)\big)=R(p'a-z'f(a)).
\]
Indeed \(e\) kills the two old summands, and \(H^{-1}e\) agrees
with \(R\) on \(N\). The value \(f(a)\) can be read by forgetting
the action on any one line.

\medskip\noindent\textbf{Reading the sum.}
The homomorphism \(\mathcal D=(\mathcal L,R_1,f,\widehat R)^t\)
is a left inverse to \((s,b',z',n)\) and has kernel \(N_1\).
The last three rows factor through \(\sigma\) and have common kernel
\(S\oplus N_1\). Since \(\sigma S=0\), their induced kernel on
the line image is \(\sigma(N_1)\). Every line lies in a plane, so
\(\mathcal D\) factors through \(\rho\). Hence
\[
 \rho(A)\cong k^{19}\oplus\rho(N_1),\qquad
 \sigma(A)\cong k^{13}\oplus\sigma(N_1).
\]

\clearpage
\setcounter{section}{0}
\renewcommand{\thesection}{I.\arabic{section}}
\renewcommand{\theHsection}{I.\arabic{section}}
\phantomsection\addcontentsline{toc}{part}{Part I. An order-three section of the underlying map}
{\color{ink}\small\bfseries PART I\par}
\smallskip
{\color{ink}\Large\bfseries An order-three section of the underlying map\par}
\section{An order-three section}\label{I:sec:theorem}
Work at \(3\) with a complete universe. Put \(k=\F_3\),
\(G=(k^3,+)\), \(V=\R[G]\ominus\R\), \(W=3V\). Thus \(\dim W=78\).
Write \(\Sp\) for the \(3\)-local sphere, \(\pi_i=\pi_i\Sp\) and
\(y=\beta_2^3\in\pi_{78}=k\{y\}\). Set
\[
 M_n=[S^{nV},S^0]^G_{(3)},\qquad K_n=\ker(\deg\Phi^G:M_n\to\Z_{(3)}),
 \qquad A=K_3/rK_4,
\]
where \(r:M_4\to M_3\) is precomposition with
\(1_{S^W}\sm a_V\) for the zero section \(a_V:S^0\to S^V\).
For \(H<G\) we have \(\dim V^H=[G:H]-1>0\).
Translation along a fixed ray nulls the restricted zero section.
Thus the proper restrictions descend to \(A\), in particular
\(\eps=\res_e^G:A\to k\{y\}\).

\begin{theorem}\label{I:thm:lift}
There is a genuine stable map \(z:S^W\to S^0\) satisfying
\begin{equation}\label{I:eq:main}
 \boxed{\quad\Phi^G z=0,\qquad 3z=0\ \text{in }M_3,\qquad
       \res_e^G z=y\ne0.\quad}
\end{equation}
In the splitting of \cite{Twelve} \(A=S\oplus S'\oplus A'\) the two old
summands have zero underlying value. Put
\(N=\ker(\eps|_{A'})\) and \(z'=\operatorname{pr}_{A'}[z]\).
Then \(y\mapsto z'\) is an order-three section of \(\eps|_{A'}\).
For every \(x'\in A'\) with \(\eps(x')=y\), including any earlier
lift projected to \(A'\), the extension class satisfies
\[
 \boxed{3x'+3N=0\quad\text{in }N/3N.}
\]
\end{theorem}

With the generator \(y\) fixed, apply \(\operatorname{Hom}(-,N)\)
to the free resolution
\(\Z_{(3)}\xrightarrow{3}\Z_{(3)}\to k\).
It identifies the class of
\(0\to N\to A'\xrightarrow{\eps}k\{y\}\to0\) in
\(\operatorname{Ext}^1_{\Z_{(3)}}(k,N)=N/3N\) by sending the
relation \(3y=0\) to \(3x'\bmod 3N\). Changing the lift changes
that representative by a triple in \(N\).

The new point is to kill the triple before the genuine transfers.
In the positive lens summand the triple of the cyclic preimage
on the \(23\)-skeleton factors through \(\beta_3\) and a map
killed by the \(27\)-cell. The representation twist requires a
compatible extension across one more quaternionic cell. A three-cell
spectrum records the exact relation satisfied by the ten-dimensional
transfer preimage. Multiplication by \(\beta_3\) kills the entire
extension obstruction in that spectrum.

\smallskip
\noindent\textit{Scope.}
The lift in \eqref{I:eq:main} is constructed afresh.
The argument allows a nonzero triple of a different representative.
The group \(N\), the complete line image and the exponent of \(A\)
remain undetermined. The only given group decomposition used is
the one in the statement. An appendix supplies the two ordinary
transfer inputs to make the lifting argument reproducible.

\clearpage
\section{Two sphere extensions and two inputs}\label{I:sec:stems}

\subsection{Products at three}
Write \(\alpha=\alpha_1\), \(b=\beta_1\), \(d=\beta_2\),
\(c=\beta_3\), of degrees \(3,10,26,42\), respectively.
We use \cite[Table~1]{IWX} for the groups including the image of
\(J\), and \cite[Theorem~7.5.3, discussion of (7.5.8) and Table~A3.4]{Rav}
for the products. Up to choices of units, the data needed here are
\begin{align}
 \pi_{45}&=(\Z/9)\{x_{45}\},\qquad 3x_{45}=\alpha c,\nonumber\\
 0&\ne \alpha b^2d^2\in\pi_{75},\qquad
       \alpha b^2d^2=3x_{75}\pmod{\im J},\label{I:eq:extensions}\\
 \pi_{68}&=k\{x_{68}\},\qquad bx_{68}=d^3=y\ne0 .\nonumber
\end{align}
Table~A3.4 omits \(\im J\). The nonzero class of the product in the
\(75\)-stem modulo \(\im J\) suffices for its nonvanishing in the
sphere. In the \(45\)-stem there is no \(3\)-primary \(J\)-summand.
In particular we use both order-nine extensions.

\begin{lemma}\label{I:lem:c}
Multiplication by \(c\) annihilates \(\pi_j\) for \(j=7,10,23,26\).
\end{lemma}
\begin{proof}
The following multiplications are injective because each source
has order three and the indicated generator has nonzero image.
\[
\begin{array}{ccl}
\toprule
 \text{source}&\text{multiplier}&\text{image of a generator}\\ \midrule
 \pi_{52}=k\{d^2\}&\alpha&\alpha d^2\\
 \pi_{68}=k\{x_{68}\}&b&y\\
 \pi_{49}=k\{\alpha b^2 d\}&d&\alpha b^2d^2\\
 \pi_{65}=k\{\alpha b d^2\}&b&\alpha b^2d^2\\
\bottomrule
\end{array}
\]
For the first row, further multiplication by \(b^2\) gives the
nonzero product in \eqref{I:eq:extensions}. As \(3b=0\),
\(\alpha(bc)=b(3x_{45})=0\), hence \(bc=0\). Then
\(b(dc)=d(bc)=0\) gives \(dc=0\). This handles
\(\pi_{10}=k\{b\}\) and \(\pi_{26}=k\{d\}\).
For \(u\in\pi_7\) we have \(d(uc)=0\) in degree \(75\), so
\(uc=0\) in degree \(49\). For every \(v\in\pi_{23}\) we likewise
have \(b(vc)=0\), giving \(vc=0\) in degree \(65\). This covers the
entire \(23\)-stem, including its \(J\)-part.
\end{proof}

\subsection{Ordinary covering transfers}
Let \(G=C\oplus D\oplus L_0\) be a direct sum of cyclic groups of
order three, and \(P=C\oplus D\). For one such factor \(H\) write
\(Y_H^i=(BH)^{(i)}\) in the standard lens model. Set
\[
 B=(Y_C^8\times Y_D^8)^{(11)},\qquad Y_j=Y_{L_0}^j .
\]
Let \(p:\widehat B\to B\) and \(q_j:\widehat Y_j\to Y_j\) be the
induced principal covers, with \(\widehat Y_j=S^j\) for \(j=23,27\).
A superscript \(!\) denotes covering transfer and \(t\) denotes
transfer followed by collapse. We suppress suspension spectra.

For one cyclic factor let \(E_j\) be the positive summand of the
reduced \(j\)-skeleton under complex conjugation. This is the
image of the idempotent \((1+\mathrm{conj})/2\). We take a fixed
basepoint and use compatible inclusions into the spectra with
disjoint basepoint. The ordinary inputs proved in
Appendix~\ref{I:app:inputs} are
\begin{align}
 &\phi:S^{10}\to B_+,\qquad \eta:S^7\to B_+,\quad
 t_p\phi=b,\qquad 3\phi=\eta\circ\Sigma^7\alpha,\label{I:eq:phi}\\
 &\psi:S^{68}\to E_{23}\longrightarrow (Y_{23})_+,\qquad
 t_{q_{23}}\psi=x_{68}.\label{I:eq:psi}
\end{align}
We use the symbol \(\psi\) also for the map before inclusion. We
need neither \(3\phi=0\) nor \(3\psi=0\) at this stage.

\section{The triple on the cyclic skeleton}\label{I:sec:cyclic}

For \(a\le j\) let \(E[a,j]=\cof(E_{a-1}\to E_j)\).
The positive cells have dimensions \(3,4,7,8,\ldots\),
or \(s\equiv3,0\bmod4\). Indeed, for
\[
 H^*(BC_3;k)=\Lambda(\ell)\otimes k[t],\qquad |\ell|=1,\quad
 t=\beta\ell ,
\]
conjugation negates both generators. The cellular differential is
three from a positive even cell to the previous odd cell and zero
otherwise \cite[Examples~2.43 and 3E.2]{Hat}. On a relative cell
sphere the sign is determined by the action modulo three.
The idempotent respects cofiber sequences, as one sees by taking
telescopes. Modulo three the cellular differential vanishes. Thus
in subquotients the classes inject into the cohomology of the
corresponding skeleton, and we have
\begin{equation}\label{I:eq:P}
 P^1(\ell t^m)=m\ell t^{m+2},\qquad P^1(t^m)=m t^{m+2}
\end{equation}
whenever the cells occur.

Let \(M=\cof(3:\Sp\to\Sp)\) have bottom map \(i_M\).
The group \(\pi_3 M=k\{i_M\alpha\}\) follows from the Moore sequence.
For \(s\equiv3\bmod4\), \(s\ge7\), the first pair of cells of
\(E[s-4,s]\) is \(\Sigma^{s-4}M\). The final attachment is nonzero
exactly when \(P^1\) from \(s-4\) to \(s\) is nonzero. A zero
attachment splits off the top. Conversely an attachment by a unit
times \(i_M\alpha\) admits a map of cofibers from the two-cell
Hopf cone that is an isomorphism on mod-three cohomology in these
two degrees. The Hopf cone has nonzero \(P^1\), by the two positive
cells of \(\HP^2\) and \(P^1(-w^2)=-2w^4\) on the complex maximal
torus, where \(|w|=2\).

\begin{proposition}\label{I:prop:triple}
There exists \(s:S^{26}\to E_{23}\) mapping to zero in \(E_{27}\).
For every \(\psi\in\pi_{68}E_{23}\) there exists
\(m\in\Z_{(3)}\) with
\begin{equation}\label{I:eq:triple}
 \boxed{3\psi=m\,s\circ\Sigma^{26}c\quad\text{in }\pi_{68}E_{23}.}
\end{equation}
\end{proposition}
\begin{proof}
First, \(\pi_{68} E_{15}=0\). In dimensions \(3,4,7,8,11,12,15\)
the possible projected stems are \(65,64,61,60,57,56,53\), all zero
at three except the first \cite[Table~1]{IWX}. The \(7\)-cell
attaches to \(\Sigma^3M\) by a unit times \(i_M\alpha\) since the
coefficient in \eqref{I:eq:P} is one. Precomposing with \(bd^2\)
kills the bottom image of the generator \(\alpha bd^2\) in the
seven-skeleton. This proves the vanishing by the successive
cell sequences. In particular the quotient induces an injection
\begin{equation}\label{I:eq:inj}
 \pi_{68}E_{23}\hookrightarrow\pi_{68}E[16,23].
\end{equation}

Write \(V_0=E[16,20]\). In \(E[16,23]\) the attaching map of the
\(23\)-cell projects to zero in \(E[19,20]\simeq\Sigma^{19}M\),
since the coefficient for \(19\to23\) is \(9\equiv0\bmod3\).
Its remaining component comes from \(\pi_{22}S^{16}=\pi_6=0\).
Choose a splitting
\[
 E[16,23]\simeq V_0\vee S^{23}
\]
compatible with the top quotient. The lower two cells of \(V_0\)
form \(S^{16}\vee S^{19}\), since \(\pi_2=0\).
The quotient by the pair is \(S^{20}\). The two zero groups
\(\pi_{48}=\pi_6=0\) give surjections
\[
 \pi_{52}\oplus\pi_{49}\twoheadrightarrow\pi_{68}V_0,\qquad
 \pi_{10}\oplus\pi_7\twoheadrightarrow\pi_{26}V_0 .
\]
Consequently
\begin{equation}\label{I:eq:lower}
 3\pi_{68}V_0=0,\qquad (\pi_{26}V_0)c=0 ,
\end{equation}
using Lemma~\ref{I:lem:c} for the latter identity.

Take the attaching map of the \(27\)-cell in \(E_{27}\).
It lands in \(E_{26}\simeq E_{24}\). Its projection to the
\(24\)-sphere belongs to \(\pi_2=0\), hence it lifts to
\(s:S^{26}\to E_{23}\). The composite with \(E_{23}\to E_{27}\)
is null. Its projection in the \(23\)-sphere before that inclusion
is a unit times \(\alpha\). Indeed the coefficient for \(23\to27\)
is \(11\ne0\) in \(k\), so the map to \(\Sigma^{23}M\) generates
\(\pi_3 M\), and \((i_M)_*:\pi_3\to\pi_3 M\) is an isomorphism.

In the chosen splitting write the images of \(\psi,s\) as
\((v,a x_{45})\), \((w,u\alpha)\), with \(u\) a unit.
Then \(3\psi\) maps to \((0,a\alpha c)\), while
\(s\circ\Sigma^{26}c\) maps to \((0,u\alpha c)\), by
\eqref{I:eq:extensions} and \eqref{I:eq:lower}. Choose \(m\) with
\(mu\equiv a\bmod3\). Injectivity in \eqref{I:eq:inj} gives
\eqref{I:eq:triple} in the original positive skeleton.
\end{proof}

\section{Extending the multiplied family}\label{I:sec:family}

\subsection{A three-cell target}
The relation in \eqref{I:eq:phi} gives a map \(a_Z:Z\to B_+\) from
\[
 Z=\cof\!\left(S^{10}\xrightarrow{(\Sigma^7\alpha,-3)}
                     S^7\vee S^{10}\right).
\]
If \(v:S^7\to Z\), \(u:S^{10}\to Z\) are the two structure maps,
we have
\[
 a_Zv=\eta,\qquad a_Zu=\phi,\qquad 3u=v\Sigma^7\alpha .
\]
There is an important further identity,
\begin{equation}\label{I:eq:Z}
 \boxed{(\pi_{33}Z)c=0\ \text{in }\pi_{75}Z .}
\end{equation}
In fact the quotient by the two lower spheres is \(S^{11}\) and
\(\pi_{33} S^{11}=\pi_{22}=0\). Thus every class comes from
\(\pi_{26}\oplus\pi_{23}\), both annihilated by \(c\) by
Lemma~\ref{I:lem:c}. This argument needs no calculation of
\(\pi_{33}(B_+)\).

\subsection{Left quaternionic lines and the extra cell}
Let \(\rho_H=\R[H]\). Write \(R=27\rho_{L_0}-3\) for the actual
\(78\)-dimensional \(L_0\)-representation and
\[
 \mathcal R_j=\widehat Y_j\times_{L_0}R,\qquad
 \xi_j=78-\mathcal R_j,\qquad j=23,27 .
\]
If \(\lambda\) denotes the faithful complex line of the cover and
\(X=\lambda_{\R}-2\), then
\begin{equation}\label{I:eq:KO}
 X^2=-3X,\qquad X^3=9X,\qquad \xi_j=-27X .
\end{equation}
Here \(\lambda_{\R}\otimes\lambda_{\R}=(\lambda^2)_{\R}+2\),
and conjugate lines have isomorphic underlying real planes.
The oriented plane has \(w_2=c_1(\lambda)\bmod2=0\) because
\(3c_1(\lambda)=0\). Consequently the stable class lifts to the
\(3\)-connected space \(B\operatorname{Spin}\), giving skeletal
filtration at least four. Multiplicativity gives \(X^7=0\)
on \(Y_{27}\). We will not require \(X^6=0\) there.

Take \(\HH^7\) with roots of unity acting on the left and
\(Y_{27}=S^{27}/L_0\). In this convention the map to quaternionic
projective space is
\[
 j:Y_{27}\to\HP^6,\qquad j([w])=\HH w
\]
using \emph{left} quaternionic lines. On the diagonal quotient
the real bundle isomorphism onto the pulled-back tautological
four-plane is
\begin{equation}\label{I:eq:left}
 [w,h]\longmapsto\ol h\,w,\qquad
 \ol{\gamma h}\,(\gamma w)=\ol h\,\ol\gamma\gamma w=\ol h\,w
 \quad(\gamma\in L_0).
\end{equation}
It is real-linear and isometric in \(h\). In coordinates
\(h=z_1+z_2\mathbf j\), the action \(h\mapsto\gamma h\)
is the sum of two faithful real planes. If \(H\) is the reduced
tautological real class, \(j^*H=2X\). The subspace \(\HH^6\)
recovers \(Y_{23}\to\HP^5\), fixing the convention on the earlier
skeleton as well.

Set \(\zeta=-17H^3\). On \(Y_{27}\) the required identity follows
integrally from
\begin{equation}\label{I:eq:KOlift}
 3j^*\zeta-\xi_{27}=-408X^3+27X=-405X^3=-5X^7=0.
\end{equation}
We use the equality for \(3j^*\zeta\). The stronger identification
of \(j^*\zeta\) with \(-9X\) on \(Y_{23}\) is unnecessary on
\(Y_{27}\). Choose a stable bundle identification on \(Y_{27}\)
and restrict this same choice to \(Y_{23}\).

\subsection{Clutching on the smaller quotient}
The class \(H\) has filtration at least four, so \(\zeta\) is
stably trivial on \(\HP^2\). Choose a trivialization. The associated
stable spherical fibration descends to
\[
 K=\HP^6/\HP^2,\qquad K_0=\HP^5/\HP^2\subset K,\qquad K/K_0=S^{24}.
\]
Use \(\Sp^{3\zeta}\) to denote the descended family for the triple.
The space \(K_0\) has cells \(12,16,20\) and is a suspension
\(\Sigma D_0\) with \(D_0\) having cells \(11,15,19\). The attachments
desuspend inductively by Freudenthal in degrees \(14,18\) on
\(10\)-connected spaces \cite[Corollary~4.24]{Hat}.
No desuspension of the \(24\)-cell is used.

Write the based clutching function of the single summand as
\(1+h:D_0\to\GL_1(\Sp)\), with \(h\) reduced in stable cohomotopy.
Its square term vanishes since the reduced diagonal lands in a
smash product starting in dimension \(22\). Hence the triple has
transition \((1+h)^3=1+3h\). To glue the constant map \(u\) on
the two cones the reduced difference to kill is
\[
 (3u)\circ\Sigma^{10}h=v\circ\Sigma^7\alpha\circ\Sigma^{10}h=0 .
\]
The middle composite lies in
\([\Sigma^{10}D_0,S^7]=[\Sigma^3D_0,\Sp]=0\), by
\(\pi_{14}=\pi_{18}=\pi_{22}=0\).
The two basepoint components agree. Thus a gluing homotopy exists,
giving a map of families over \(K_0\)
\begin{equation}\label{I:eq:f}
 f:S^{10}\longrightarrow Z\sm\Sp^{3\zeta}.
\end{equation}
Normalize it to \(u\) at a basepoint. Equations \eqref{I:eq:left}
and \eqref{I:eq:KOlift} identify its pullback on \(Y_{23}\) with a
map into \(Z\sm\Sp^{\xi_{23}}\). Fiber coordinates at the chosen
sheet can be fixed in advance by a constant change of coordinates.

\subsection{The obstruction on the 24-cell}
\begin{lemma}\label{I:lem:extend}
The family \(f\circ\Sigma^{10}c\) with source \(S^{52}\) extends
over \(K\) as a map to \(Z\sm\Sp^{3\zeta}\).
\end{lemma}
\begin{proof}
Trivialize the target family on the disk of the last cell. In that
trivialization the boundary value of \(f\) is represented by a
map \(S^{10}\sm S^{23}_+\to Z\). Its reduced component belongs
to \(\pi_{33}Z\). Precomposing in the first factor with
\(\Sigma^{10}c:S^{52}\to S^{10}\) sends the reduced component to
zero in \(\pi_{75}Z\) by \eqref{I:eq:Z}. Thus the new boundary map is
homotopic to a constant family, which extends over the disk.
The homotopy gives compatibility with the original restriction
along the attaching map. This proves the assertion for the
multiplied family, with no vanishing claim for the obstruction
of \(f\) itself.
\end{proof}

\section{An actual null triple in the Thom spectrum}\label{I:sec:null}

Write \(\iota:Y_{23}\to Y_{27}\) for inclusion and
\(\iota^\xi:Y_{23}^{\xi_{23}}\to Y_{27}^{\xi_{27}}\)
for the induced Thom map. Take homotopy colimits of the pulled-back
map \eqref{I:eq:f} and of the extended family of Lemma~\ref{I:lem:extend}.
Using the description of Thom spectra in \cite[(2.26)]{ABGHR} gives
\begin{align*}
 F &: S^{10}\sm (Y_{23})_+ \longrightarrow Z\sm Y_{23}^{\xi_{23}},\\
 H_1 &: S^{52}\sm (Y_{27})_+ \longrightarrow Z\sm Y_{27}^{\xi_{27}} .
\end{align*}
Compatibility on \(Y_{23}\) gives the equality of stable maps
\begin{equation}\label{I:eq:square}
 (1\sm\iota^\xi) F (\Sigma^{10}c\sm 1)
      =H_1(1\sm\iota_+) .
\end{equation}
It is essential here that \(F\) and the extension come from maps of
families with the same bundle identification.

Let \(\bar s:S^{26}\to (Y_{23})_+\) be the map of
Proposition~\ref{I:prop:triple} followed by inclusion of the summand.
Thus \(\iota_+\bar s=0\) and \(3\psi=m\bar s\circ\Sigma^{26}c\)
as maps into \((Y_{23})_+\). Form the two classes
\begin{align}
 \Gamma_{23}
  &=(a_Z\sm1)F\Sigma^{10}\psi:
    S^{78}\longrightarrow B_+\sm Y_{23}^{\xi_{23}},\nonumber\\
 \Gamma_{27}
  &=(1\sm\iota^\xi)\Gamma_{23}:
    S^{78}\longrightarrow B_+\sm Y_{27}^{\xi_{27}} .
 \label{I:eq:gamma}
\end{align}

\begin{proposition}\label{I:prop:null}
We have \(3\Gamma_{27}=0\) in \(\pi_{78}(B_+\sm Y_{27}^{\xi_{27}})\).
\end{proposition}
\begin{proof}
With the even suspension degree \(42\) of \(c\), moving it past the
\(26\)-sphere has positive sign. Substituting the actual factorization
of \(3\psi\) and then \eqref{I:eq:square} gives
\begin{align*}
 3\Gamma_{27}
 &=m(a_Z\sm1)(1\sm\iota^\xi) F
       (\Sigma^{10}c\sm1)(1_{S^{52}}\sm\bar s)\\
 &=m(a_Z\sm1)H_1(1_{S^{52}}\sm\iota_+\bar s)=0 .
\end{align*}
In this calculation the class is first included in the larger
Thom spectrum. No nullhomotopy of \(3\Gamma_{23}\) is required.
\end{proof}

The value of the final underlying class can be computed on the smaller
skeleton because \(\Gamma_{27}\) comes from \(\Gamma_{23}\).
We next verify this compatibility for the genuine transfers.

\section{The genuine lift}\label{I:sec:actual}

We work with the genuine transfer of a principal cover over a
trivial base, also allowing a bundle over the base as a Thom
coefficient. For a disk model, embed the sheets equivariantly into
a finite sum of regular representations using local sheet labels
and a partition of unity. At each point a positive weight separates
the sheets. By compactness take a common radius of disjoint disks.
Record the sheet, translate each disk center to the origin, send
the interior radially onto the auxiliary representation, and
collapse the complement. The bundle coordinate is carried along.
Desuspending gives the genuine map in the complete universe.
Forgetting the action gives the ordinary disk transfer.

\subsection{Plane factor}
Using inflation along the projections of the direct sum, set
\begin{equation}\label{I:eq:Delta}
 \Delta=W-\infla R=(3\rho_C\otimes\rho_D-27)\otimes\rho_{L_0}.
\end{equation}
For the real regular bundles \(\mathcal C,\mathcal D\) on \(B\),
let \(X_C=\mathcal C-3,\ X_D=\mathcal D-3\). From \eqref{I:eq:KO}
and the filtration-four bound,
\[
 3\mathcal C\otimes\mathcal D-27
   =9X_C+9X_D+3X_C X_D=X_C^3+X_D^3-X_C^2X_D=0 .
\]
Each term on the right has filtration at least twelve on the
eleven-dimensional base. Choose an oriented stable trivialization,
pull it to \(\widehat B\) and tensor with \(\rho_{L_0}\).
The tensor factor retains its action. Adding copies of
\(\rho_{L_0}\) gives an actual equivariant bundle isomorphism.
Compactification and collapse after the genuine transfer give
\begin{equation}\label{I:eq:k}
 k_G:B_+\sm S^\Delta
  \xrightarrow{p_G^!\sm1}\widehat B_+\sm S^\Delta
  \longrightarrow S^0 .
\end{equation}
Its underlying map \(k_0:B_+\to S^0\) satisfies \(k_0\phi=b\).
Indeed, the covering space of an eight-skeleton is the union of
three eight-disks along their common boundary, hence equivalent
to \(S^8\vee S^8\). The reduced stable splitting of the full
product cover is \(4S^8\vee 4S^{16}\). Its eleven-skeleton
\(\widehat B\) has the same stable homotopy in degree ten since the
relative cells start in dimension twelve. The reduced group in
degree ten is zero by \(\pi_2=0\). Thus \(p^!\phi\) comes from the
bottom sphere, where the chosen framing has degree \(+1\). This
proves \(k_0\phi=t_p\phi=b\).

\subsection{Cyclic factor and the order}
Choose a complement \(\nu\) with
\(\nu\oplus\mathcal R_{27}\cong\underline{\R}^{m_0}\).
Use its restriction \(\nu_j\) for \(j=23,27\).
Each \(\Gamma_j\) of \eqref{I:eq:gamma} corresponds to an ordinary
map \(\Gamma_j^\nu:S^{m_0}\to B_+\sm Y_j^{\nu_j}\).
Give that map trivial action, smash with \(S^R\), and form
\begin{equation}\label{I:eq:genuine}
\begin{aligned}
 S^{m_0}\sm S^R
 &\xrightarrow{\Gamma_{j,\triv}^\nu\sm1}
 B_+\sm Y_j^{\nu_j}\sm S^R\\
 &\xrightarrow{1\sm q_{j,L_0}^!\sm1}
 B_+\sm\widehat Y_j^{q_j^*\nu_j}\sm S^R
 \ \cong\ B_+\sm(\widehat Y_j)_+\sm S^{m_0}
 \longrightarrow B_+\sm S^{m_0}.
\end{aligned}
\end{equation}
The identification uses the diagonal action on
\(q_j^*\mathcal R_j=\widehat Y_j\times R\).
Desuspend to obtain a genuine \(L_0\)-map
\(\Lambda_j:S^R\to B_+\). Every step is additive in
\(\Gamma_j\). Proposition~\ref{I:prop:null} therefore gives
\[
 3\Lambda_{27}=0 .
\]
The square of covers over \(\iota\) is a pullback. Restrict the
embedding and disks for \(q_{27}\) and the complement to the
smaller base. Then \eqref{I:eq:gamma} and the disk model give
\(\Lambda_{27}=\Lambda_{23}\) after collapse of the covering
parameter. In particular the order and the following value
refer to the same map.

\subsection{Underlying value and the final composite}
Pull \((a_Z\sm1)f\) back along the cyclic cover of \(Y_{23}\),
using the chosen bundle identification and canonical trivialization
on the cover. Collapsing the parameter gives
\[
 \widehat F:S^{10}\sm S^{23}_+\longrightarrow B_+ .
\]
By naturality of the finite transfer for maps of families,
\begin{equation}\label{I:eq:value}
 \res_e^{L_0}\Lambda_{23}
   =\widehat F(1\sm q_{23}^!)\Sigma^{10}\psi .
\end{equation}
Here the transfer on the right precedes collapse. To check
naturality including the gluing homotopy, regard the transfer
of a family as its map to the finite sum over the sheets. For
a finite cover this sum is both the left and right Kan extension
of the pulled-back family, since finite sums are products in
spectra. Under the right adjunction the disk map projects onto
one marked sheet on the cover. Its center varies continuously.
Translate to the origin and deform the radial collapse to the
identity by letting \(1/r\) tend to zero in
\(u\mapsto u/(1-\lVert u\rVert/r)\) inside the disk of radius
\(r\). This identifies the adjoint with the identity of the
whole pulled-back family. Thus the diagonal is natural for maps
of families and their homotopies. Passing to homotopy colimits
using the left adjunction gives \eqref{I:eq:value}.

The restriction of \(k_0\widehat F\) to \(S^{10}\) is \(k_0\phi=b\).
The other component is in \(\pi_{33}=0\) since
\(S^{10}\sm S^{23}_+\simeq S^{10}\vee S^{33}\).
This checks the effect of the framing and the gluing choice
after composition with \(k_0\). We obtain
\[
 k_0\res_e^{L_0}\Lambda_{27}
       = b\,t_{q_{23}}\psi = b x_{68}=y.
\]
Inflate \(\Lambda_{27}\) to \(G\) and stabilize in the complete
universe. Define
\begin{equation}\label{I:eq:z}
 \boxed{\displaystyle
 z:S^W\cong S^{\infla R}\sm S^\Delta
 \xrightarrow{\infla\Lambda_{27}\sm1}B_+\sm S^\Delta
 \xrightarrow{k_G}S^0 .}
\end{equation}
Equation~\eqref{I:eq:Delta} verifies the grading. The factor
through \(\widehat B_+\sm S^\Delta\) has contractible geometric
\(G\)-fixed points, since the \(P\)-action on \(\widehat B\) is
free. Hence \(z\in K_3\). We have \(3z=0\) by additivity, and the
underlying calculation makes its order exactly three.

\section{The class in the actual cokernel}\label{I:sec:coker}

For every line \(L<G\) the class \(y_L=\mtr_e^L y\) satisfies
\[
 \res_e^L y_L=3y=0,\qquad
 \res_e^L\res_L^G z=y\ne0 .
\]
Indeed, in the genuine double-coset formula
\cite[Proposition~4.37]{Sch} the action on the underlying
representation sphere has degree one since \(G\) has odd order.
The thirteen restrictions refer to the single map \eqref{I:eq:z}.
Its class \([z]\in A\) is nonzero since \(r\) restricts to zero at
\(e\), and \(3[z]=0\) follows from the actual null triple.

Use the given direct summands \(S,S'\cong k^6\) generated by the
previous line transfers and corrected plane transfers. Their
underlying values are zero. In fact the index of a proper subgroup
is divisible by three and the target \(\pi_{78}\) has exponent
three. The same double-coset formula therefore kills the underlying
value of each transfer and of any correction by the old columns.
For the given projection \(p':A\to A'\) set \(z'=p'[z]\).
Then \(3z'=0\) and \(\eps(z')=y\). Thus
\[
 \iota_y:k\{y\}\longrightarrow A',\qquad
 \iota_y(a y)=a z',\qquad \eps\iota_y=1.
\]
For any such \(x'\), put \(n=x'-z'\). This is an
actual element of \(N\) since \(\eps(x')=\eps(z')\). We have
\[
 3x'=3n,\qquad 3x'+3N=0\in N/3N .
\]
This proves Theorem~\ref{I:thm:lift}. In particular the section uses
one new choice of genuine map. The comparison \(x'-z'\in N\)
computes the coset for every initial lift.

In particular the splitting and the residual identities are
\[
 \boxed{A=S\oplus S'\oplus k z'\oplus N,\qquad
        U\subseteq N,\qquad 3A=3N.}
\]
Here \(U\subseteq A'\) is the given kernel of the plane restrictions.
It lies in \(N\) by transitivity. The known equality \(3U=0\)
continues to hold. We have not shown \(3N=0\) or determined the
order of a different initial lift \(x'\).

\setcounter{section}{0}
\renewcommand{\thesection}{I.\Alph{section}}
\renewcommand{\theHsection}{I.app.\Alph{section}}
\section{The two ordinary inputs}\label{I:app:inputs}

We give the arguments for \eqref{I:eq:phi} and \eqref{I:eq:psi}
so that the lifting proof can be checked separately from the
earlier line calculation. Except where specified, the sphere
groups and products below are those of \cite[Table~1]{IWX}
and \cite[Theorem~7.5.3 and Table~A3.4]{Rav}.

\subsection{A Hopf extension and its square}
The geometric Kahn--Priddy theorem \cite[Theorem~0.1]{LR}
gives surjectivity of the covering transfer followed by collapse
from \(\pi_i((BC_3)_+)\) to \(\pi_i\) for \(i>0\), localized at
three. The induced framing in that theorem is the framing obtained
by pulling a Pontryagin--Thom representative through the covering
disks. Conjugation lifts to the covers and leaves the transfer
unchanged. In degrees three and \(68\) we can project a preimage
onto the positive summand and remove its basepoint component,
whose transfer is multiplication by three.

Choose a preimage of \(\alpha\) on the three-skeleton by connectivity
and include into \(E_6\simeq E_4\simeq\Sigma^3 M\).
Its composite with \(\alpha\) becomes null in \(E_7\) by the
attachment described in Section~\ref{I:sec:cyclic}.
Writing \(C_\alpha=\cof(\alpha:S^3\to\Sp)\), extend to
\(g:J_0=\Sigma^3 C_\alpha\to E_8\). Denote the composite with
transfer and collapse by \(a_0:J_0\to\Sp\), so that
\(a_0|_{S^3}=\alpha\). With \(h_0=\Sigma^3a_0\) and top quotient
\(p_{10}:\Sigma^6 C_\alpha\to S^{10}\), one has
\[
 \alpha h_0=\delta b p_{10}\qquad(\delta\in\Z_{(3)}^\times).
\]
Indeed \(\alpha^2=0\) gives factorization through \(p_{10}\).
If the composite were zero, \(\alpha\) would extend over
\(\cof h_0\). Its extension would have cofiber with cells
\(0,4,8,12\) and three adjacent Hopf attachments. The three
successive \(P^1\)'s would be nonzero on adjacent pairs. This
contradicts \((P^1)^2=2P^2,\ P^2P^1=0\) \cite[\S4.L]{Hat}.
The assertion follows from \(\pi_{10}=k\{b\}\).

We will also use \(\theta_{37}\in\pi_{37}=k\{\theta_{37}\}\)
with \(\alpha\theta_{37}=b^4\). To see this, lift
\(b^3:S^{40}\to S^{10}\) along \(p_{10}\), possible by
\(\pi_{33}=0\). Compose the lift with \(\delta^{-1}h_0\).

Write \((-)^{\mathrm{sym}}\) for the positive summand under
exchange of two identical smash factors. Both cells of \(J_0\)
are odd. Exchange acts by \(-1\) on the bottom and top homology
of \(J_0\sm J_0\) and interchanges the middle generators with
a minus sign. Thus the symmetric summand has free rank-one
\(\Z_{(3)}\)-homology in degree ten only. Connectivity and the
first nonzero Hurewicz isomorphism applied also to the cofiber
give \((J_0\sm J_0)^{\mathrm{sym}}\simeq S^{10}\).
Projection from \(S^3\sm J_0\) to that summand is a unit times
\(p_{10}\) by the middle homology calculation. The map
\(a_0\sm a_0\) is symmetric and restricts on \(S^3\sm J_0\)
to \(\alpha h_0\) up to sign. Taking the same \(g\) on the two
cyclic factors and rescaling therefore yields
\(\phi_8:S^{10}\to (E_8\sm E_8)^{\mathrm{sym}}\) with product
transfer \(b\). Product transfers agree with the smash of the two
transfers by direct sum of the disk embeddings.

\subsection{Controlling the triple of the plane input}
Put \(F_0=E_4\sm E_4\), \(T=E_8\sm E_8\).
The quotient \(T/F_0\) starts in dimension ten, with cells
\((3,7),(7,3)\). The boundary onto them from
\((3,8),(4,7),(7,4),(8,3)\) has matrix
\[
 \begin{pmatrix}-3&3&0&0\\0&0&-3&3\end{pmatrix}.
\]
Hence \(\pi_{10}(T/F_0)\cong H_{10}(T/F_0;\Z_{(3)})=k^2\).
Lift \(3\phi_8\) to \(F_0\) and average the lift under exchange.
The two odd suspensions show
\(F_0^{\mathrm{sym}}\simeq\Sigma^6(M\sm M)^-\simeq\Sigma^7 M\).
For the last equivalence the top quotient on the first factor
takes the two mod-three generators \(e_1\otimes e_0-e_0\otimes e_1\)
and \(e_1\otimes e_1\) of the negative part to a basis on
\(\Sigma M\). The finite \(3\)-local cofiber is contractible by
finite generation and Hurewicz. As \(\pi_3 M=k\{i_M\alpha\}\),
the triple factors through \(\Sigma^7\alpha\).
The eleven-skeleton of the product induces isomorphisms in degrees
seven and ten since the cofiber starts in degree twelve. Lifting
the two maps and their equality to \(B_+\) proves \eqref{I:eq:phi}.

\subsection{Descending the cyclic input}
Choose a positive reduced preimage of \(x_{68}\) by Kahn--Priddy.
It is supported on the \(68\)-skeleton. The projection to the
\(68\)-cell vanishes since it is killed by three in \(\Z_{(3)}\).
For the remaining positive cells \(23<s<68\), the only nonzero
\(\pi_{68-s}\) are the six order-three groups in the table.
\[
\begin{array}{c c c c}
\toprule
 s &68-s &\text{generator}&\text{subquotient used}\\ \midrule
 55&13&\alpha b&E[47,55]\\
 48&20&b^2&E[44,48]\\
 39&29&\alpha d&E[39,43]\\
 32&36&bd&E[28,32]\\
 31&37&\theta_{37}&E[27,31]\\
 28&40&b^4&E[28,32]\\ \bottomrule
\end{array}
\]
For \(s\equiv0\bmod4\), the first two cells of \(E[s-4,s]\)
split as \(S^{s-4}\vee S^{s-1}\) since \(\pi_2=0\).
The last attachment has components \((u_0\alpha,3)\) with \(u_0\)
a unit when \(P^1\) from the first cell is nonzero. This follows
by collapsing the middle sphere in that wedge. Hence projections
in dimensions \(48,32\) are impossible by the coefficients \(22,14\)
in \eqref{I:eq:P} and the nonzero products \(\alpha b^2,\alpha bd\).
In dimension \(31\) the coefficient \(13\) gives obstruction
\(i_M\alpha\theta_{37}=i_M b^4\ne0\), as \(\pi_{40}=k\{b^4\}\).

The \(43\)-cell in \(E[39,43]\) attaches by a unit times \(i_M\alpha\)
since the coefficient is \(19\). Precompose with \(d\) to see that
the bottom image of \(\alpha d\) dies. Thus after inclusion into
\(E_{43}\) a class of filtration \(39\) comes from \(E_{38}\).
Likewise the \(32\)-cell in \(E[28,32]\) has attachment
\((u_0\alpha,3)\). Precompose with \(\theta_{37}\) to obtain
\((u_0 b^4,0)\). A class from filtration \(28\) therefore comes
from \(E_{27}\) after inclusion into \(E_{32}\). Both steps
preserve the infinite-skeleton class.

For the \(55\)-cell let \(Z_0=E[47,52]\), with cells
\(47,48,51,52\). The \(51\)-cell attaches by a unit times
\(i_M\alpha\) since the coefficient is \(23\).
The factorization through the bottom sphere gives a map
\(D_1=\Sigma^{47}C_\alpha\to Z_0\) by units on cells
\(47,51\), with cofiber filtered by cells \(48,52\).
The final attachment \(a_{55}:S^{54}\to Z_0\) lifts to
\(\tilde a:S^{54}\to D_1\) by \(\pi_6=\pi_2=0\).
The projection of \(\tilde a\) onto the \(51\)-sphere is a unit
times \(\alpha\). Indeed the induced map of cofibers is an
isomorphism in mod-three cohomology in degrees \(51,55\), where
the coefficient of \(P^1\) is \(25\).

If \(\tilde a\alpha=0\), a suspended \(\alpha:S^{58}\to S^{55}\)
would lift to \(\cof\tilde a\). Attaching a \(59\)-cell by this
lift produces the prohibited three successive nonzero \(P^1\)'s
on cells \(47,51,55,59\). Hence \(\tilde a\alpha\ne0\).
Since \(\alpha^2=0\) it comes from a unit times \(b\) on the
\(47\)-sphere. Therefore \(a_{55}\alpha b\) is a unit times the
bottom image of \(b^2\) in \(\pi_{67}Z_0\). Attaching the
\(48\)-cell takes \(\pi_{20}=k\{b^2\}\) modulo three. The next two
attachments could kill it only through \(\pi_{17}\) and \(\pi_{16}\),
both zero. This excludes a nonzero top projection in degree \(55\).
The successive descents by exactness now give \eqref{I:eq:psi}.

\clearpage
\setcounter{section}{0}
\renewcommand{\thesection}{II.\arabic{section}}
\renewcommand{\theHsection}{II.\arabic{section}}
\phantomsection\addcontentsline{toc}{part}{Part II. Six further classes detected on lines}
{\color{ink}\small\bfseries PART II\par}
\smallskip
{\color{ink}\Large\bfseries Six further classes detected on lines\par}
\section{A negative answer to the line exhaustion question}\label{II:sec:statement}

Work at \(3\) in a complete universe. Set \(k=\F_3\),
\(G=(k^3,+)\), \(V=\R[G]\ominus\R\), \(W=3V\), and
\[
 M_n=[S^{nV},S^0]^G_{(3)},\qquad
 K_n=\ker(\deg\Phi^G:M_n\longrightarrow\Z_{(3)}),\qquad
 A=K_3/rK_4 .
\]
Here \(r(u)=u(1_{S^W}\sm a_V)\) uses the last zero section
\(a_V:S^0\to S^V\). For \(H<G\) a fixed ray in \(V^H\)
nulls the restricted zero section. Write \(T_H=[S^{W|_H},S^0]^H_{(3)}\)
and let \(\sigma,\rho\) be the maps from \(A\) given by all
thirteen line and all thirteen plane restrictions, respectively.
Write \(\Sp\) for the local sphere, \(\pi_i=\pi_i\Sp\),
\(y=\beta_2^3\in\pi_{78}=k\{y\}\), \(y_L=\mtr_e^L y\). We use the
given splitting
\[
 A=S\oplus S'\oplus A',\qquad
 A'=k z'\oplus N,\qquad
 N=\ker(\eps|_{A'}),\qquad \eps=\res_e^G .
\]
Its precise input properties are listed below.

\begin{theorem}\label{II:thm:answer}
The old six line tables and the order-three section do not
exhaust the line image. In fact there are maps
\(n:k^6\to N\) and \(R:N\to k^6\), with \(R\) factoring
through \(\sigma|_N\), for which \(Rn=1\). Thus
\begin{equation}\label{II:eq:main}
 \boxed{\sigma(N)\supseteq k^6,\qquad
 N=n(k^6)\oplus N_1,\qquad A\cong k^{19}\oplus N_1 .}
\end{equation}
For each nonzero \(\lambda\in G^*\) the construction gives one
genuine map \(x_\lambda:S^W\to S^0\) in \(K_3\), killed by three,
with \(\res_{\ker\lambda}^G x_\lambda=0\). There are homomorphisms
\(E_L:T_L\to k\), \(E_L(y_L)=0\), such that on all thirteen
lines
\begin{equation}\label{II:eq:read}
     E_{\ang{v}}\res_{\ang{v}}^G x_\lambda
                 =\lambda(v)^2\qquad(v\ne0).
\end{equation}
The same readings hold after projection to the prescribed \(N\).
\end{theorem}

\noindent
Here \(N_1=\ker R\) is a choice of complement. For \(U=\ker\rho\)
the consequences include \(U\subseteq N_1,\ 3U=0,\ 3A=3N_1\).
The full group \(N\), its complete line image, the order of a
different lift \(x'\), and the assertion \(3A=0\) remain open in
this note.

\medskip
\noindent\textbf{One witness.}
For \(\lambda=e_1^*\) the new reading is one on the
nine lines off the plane \(v_1=0\), and zero on its four
lines. The readings kill the twelve columns of \(S,S'\).
First forget on one line to exclude the section.
The reading is obtained from the \(BP\)-homology extension
of a mapping cone on the cyclic subgroup. The construction
of the underlying genuine map occupies Sections~\ref{II:sec:square}--\ref{II:sec:cyclic}.
The extension and the common left inverse are in Sections~\ref{II:sec:ext}--\ref{II:sec:split}.

\clearpage
\subsection{Inputs and logic of the proof}
The previous return results are used with the following hypotheses.
This separates the new topological assertions from the old choice
of coordinates.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt]
\item The old maps \(s,b':k^6\to A\) have images \(S,S'\).
Their simultaneous left inverse is \((\mathcal L,R_1)\).
Thus \(A'=\ker\mathcal L\cap\ker R_1\). Both old images have
zero underlying value. One has \(\sigma S=0\) and
\[
 \sigma S'=\{(q(v)y_{\ang{v}})_{[v]}:
                 q\in\operatorname{Sym}^2(G^*)\},\qquad
 R_1\text{ factors through }\sigma .
\]
Here \([v]\) runs over nonzero vectors up to sign.
\item The given \(z'\in A'\) has order three and
\(\eps z'=y\). Also \(U\subseteq N,\ 3U=0\).
The equality of degree images in layers three and four is needed
only for the interpretation as the full return cokernel.
\end{enumerate}
These inputs follow from \cite{Twelve} and Theorem~\ref{I:thm:lift}.
We use no bound on the size of the remaining groups.

\medskip\noindent
The proof first constructs a plane map with coefficients in the
Smith--Toda complex \(Q=V(1)\). For a plane \(P\) put
\[
   W_P=6+9V_P,\quad V_P=\R[P]\ominus\R,\quad
   X_P=(BP)^{78-W_P}.
\]
In \(BP\) as a space the letter \(B\) denotes classifying space.
For Brown--Peterson theory use \(E=\mathrm{BP}_{(3)}\) and
\(B=E_*\). Write \(u=v_1,\ v=v_2,\ w=v_3\) in coefficient
calculations. In those calculations \(v\) denotes the generator
of degree \(16\). Denote by \(t_P:X_P\to\Sp\) the transfer of
the principal \(P\)-cover with its canonical trivialization on
the cover, followed by collapse. The definition on finite
bases will suffice for constructing the genuine representatives.
The main intermediate result is
\begin{equation}\label{II:eq:plane}
 \boxed{\ \exists\,h:S^{80}\to Q\sm X_P,\qquad
       h_E\big((1_Q\sm t_P)h\big)=v^5\in E_{80}Q .\ }
\end{equation}
Here \(h_E\) denotes the \(E\)-Hurewicz homomorphism.
The proof of \eqref{II:eq:plane} uses a filtered square of two circle
bundles. On its second page the only possible outgoing lengths
for the chosen class are \(5,9,13\). The fifth differential
requires both a filtered covering transfer and a finite
trivialization of the twisted coefficient family.
After \eqref{II:eq:plane} we construct \(x_\lambda\) by two genuine
maps. A cyclic extension class then supplies the readings in
\eqref{II:eq:read}.

\section{The coefficient spectra and the filtered square}\label{II:sec:square}

\subsection{Moore and Smith--Toda coefficients}
Use the cofiber sequences
\[
 \Sp\xrightarrow{3}\Sp\xrightarrow{i_M}M
     \xrightarrow{p_M}\Sigma\Sp,\qquad
 \Sigma^4 M\xrightarrow{a}M\longrightarrow Q
     \xrightarrow{p_Q}\Sigma^5 M,
 \qquad E_*Q=B/(3,u).
\]
Here \(a\) is the Adams self-map with \(E_*a=u\) on \(B/3\).
For clarity, the primitive \(u\bmod3\) on \(M\) has no possible
differential target since a normalized positive cobar factor
has degree at least four. It is realized in \(\pi_4M\).
The sequence of \(M\), with \(\pi_1M=0\), gives \(3\,1_M=0\),
so it extends to \(a\). Its restriction to the bottom generates
\(\pi_4 M=k\) and \(p_M a i_M\) is a unit times the Hopf map
\(\alpha\in\pi_3\). The choice of extension is unique by
\(\pi_5M=0\). We use the corresponding \(V(1)\).
We have \(\pi_5 M=\pi_6 M=0\), and \(a_*:\pi_0 M\to\pi_4 M\)
is an isomorphism. Therefore \(\pi_5Q=\pi_6Q=0\), giving
\([\Sigma^5M,Q]=0\). Restriction \([Q,Q]\to[M,Q]\) is
injective and \(3\,1_Q=0\). The sphere groups here and below
are taken at three \cite[Table~1]{IWX}.

We need two specific inputs from \cite[proof of Corollary~1.2,
Remark~8.2 and Proposition~7.1]{BP}. The class \(v^5\)
is realized on \(Q\), and
\begin{equation}\label{II:eq:b5}
    b^5\sm 1_Q:\Sigma^{50}Q\longrightarrow Q
       \quad\text{is null},\qquad b=\beta_1.
\end{equation}
The first fact will control a differential in the untwisted
calculation. The second is a statement about a map of spectra.
No ring structure on \(Q\) will be used.

\subsection{The two bundles}
Let \(P=C\oplus D\) be a product of two cyclic groups and let
\(T=(\C\mathrm P^\infty)^2\) with line bundles \(\gamma,\delta\).
Use \(\gamma^3,\delta^3\) for their tensor cubes. Put
\[
 \mathscr D=\{\gamma,\delta,\gamma\delta,\gamma\delta^{-1}\},
 \qquad \xi=9\sum_{\ell\in\mathscr D}(2-\ell_{\R}).
\]
The simultaneous unit circle bundle \(Y\) of \(\gamma^3,\delta^3\)
is the product of infinite threefold lens spaces. The restriction
of \(\xi\) to \(Y=BP\) is \(78-W_P\), by the four pairs of
characters. We use \(\eta=0\) and \(\eta=\xi\) in the same
construction.

Let \(C_{ab}=T^{\eta+a\gamma^3+b\delta^3}\) for \(a,b\in\{0,1\}\),
with complex bundles interpreted as real bundles where appropriate.
The two zero sections give a square with these four vertices.
Its total fiber is \(Y^\eta\), by the sphere and disk bundle
sequence applied twice. Here and in cohomology the common
coefficient \(Q\) can be smashed in afterwards.
The square gives a decreasing, three-step filtration \(L\)
of \(Y^\eta\) with
\begin{equation}\label{II:eq:L}
  \operatorname{gr}^j L=\Sigma^{-j}
     \bigvee_{a+b=j} C_{ab},\qquad 0\le j\le2 .
\end{equation}
For example write the punctured limit as the fiber of
\(C_{10}\vee C_{01}\to C_{11}\) with a difference of the maps.
Then \(L_1\) is the loop of this limit and \(L_2=\Sigma^{-2}C_{11}\).
The graded boundaries are the two zero sections with the
alternating sign on the square. The symmetry interchanging
factors has the additional sign \((-1)^{ab}\) on that vertex.
This is the interchange of the two fiber coordinates.

Use coordinate inversions and interchange, a group of order eight.
On the four weight spaces in \(\eta\) apply the character
permutations and conjugations on constant and moving planes
together, so the bottom orientation of the virtual bundle is
unchanged. On an extra cube line use its ordinary conjugation.
We use the summand given by averaging these eight actions.
The averaging is exact over \(\Z_{(3)}\). All finite restrictions to
\((\C\mathrm P^d)^2\) use the same conventions.

\subsection{Total filtration}
Let \(I=\operatorname{fib}(\Sp\to E)\). Use the ordinary
\(E\)-Adams tower \(T_i^E(X)=I^{\sm i}\sm X\) with \(T_0^E(X)=X\).
Its product is the filtered Adams pairing
\cite[Construction~2.2 and Proposition~2.14]{MNN},
\cite[Example~2.5.2]{BJM}. We use that \(E\) is associative,
even \(E_4\), by \cite[Theorem~1.1]{BM}.
More explicitly, the cobar resolution \(X\sm E^{\sm(\bullet+1)}\)
gives this tower by fibers of the partial totalizations under
\(X\). The cosimplicial pairing gives the filtered pairing,
with cup product on normalized cochains. We use the Adams
tower itself, before any change of filtration to put its
second page in degree one of a new tower.

Form the convolution of \(T_\bullet^E(Q)\) with \(L_\bullet\),
using homotopy colimits over \(i+j\ge s\) for stage \(s\).
The cofiber in degree \(s\) is the direct sum, over \(i+j=s\),
of the smash products of the respective graded pieces.
This follows by attaching the pairs \(i+j=s\) to the diagram
for \(s+1\), with the union of the two preceding faces as
attaching object. The first differential is the sum of the
two boundary operators with the total-complex sign.
With \((s,t)\) denoting filtration and internal degree we obtain
\begin{equation}\label{II:eq:ss}
 \mathscr E_1^{s,t}=
    \bigoplus_{a+b+i=s} C^{i,t}_{E_*E}(E_*(Q\sm C_{ab}))
 \ \Longrightarrow\ \pi_{t-s}(Q\sm Y^\eta).
\end{equation}
The notation \(C^{i,t}\) means the normalized cobar group.
This identification is the usual one for the Adams tower by
flatness of \(E_*E\) \cite[Chapters~2 and 4]{Rav}.
There is no flatness assumption on \(E_*Q\). The \(C_{ab}\)
are free over \(B\) in \(E\)-homology, so their coefficient
modules here are obtained by reduction modulo \((3,u)\).
The powers of \(I\) have connectivity increasing at least
linearly and \(L\) has just three terms of bounded below
spectra. Thus convergence is strong, also on the infinite base.
The edge in filtration zero is induced by
\(Q\sm Y^\eta\to Q\sm C_{00}\) followed by the \(E\)-Hurewicz map.

The two inversion projections leave only internal degrees
divisible by four, since both the coefficients and the
cooperations are concentrated in those degrees and the
normalized fiber shifts in \eqref{II:eq:L} have already entered \(s\).
It follows that a differential \(d_r\) of bidegree \((r,r-1)\)
can be nonzero only for \(r\equiv1\bmod4\).

\section{Computation on the second page}\label{II:sec:arith}
\subsection{Coordinates, grading and signs}
We describe the entire calculation needed from \eqref{II:eq:ss}.
Let \(\Gamma=E_*E\). A bar records successive strict arrows,
with coefficients at the left endpoint. Use the convention
\(\phi=\log_{\rm left}^{-1}\log_{\rm right}\),
\(\log(z)=\sum_{n\ge0}\ell_n z^{3^n}\). Thus
\(\phi\) carries the right formal group to the left. With
\(\ell_0=t_0=1\), the formulas are
\[
 3\ell_n=\sum_{i=0}^{n-1}\ell_i v_{n-i}^{3^i}
 \quad(n\ge1),\qquad
 \ell_n^{\rm right}=\sum_{i=0}^n\ell_i t_{n-i}^{3^i}.
\]
See \cite[Theorems~4.1.18--19 and (A2.2.1)]{Rav}.
The left label is also the location of the homology basis.
In this convention the first face transports the next basis
back to the left, using the right unit on its coefficient.

In degrees through \(96\) work over
\(B/(3,u)=k[v,w,\ldots]\) with no higher generator in range.
For a second arrow \(s_i\) the right units and composition are
\begin{align*}
 v_R&=v,\qquad w_R=w+v t_1^9-v^3t_1,\\
 T_1&=t_1+s_1,\qquad T_2=t_2+s_2+t_1s_1^3,\\
 T_3&=t_3+s_3+t_1s_2^3+t_2s_1^9
               -v(t_1^3s_1^6+t_1^6s_1^3).
\end{align*}
In a middle face the coefficients of a composite must be
pulled through every preceding arrow. Here the only positive
coefficient needed in those formulas is \(v\), which is invariant.
This simplification is specific to the indicated quotient.

Use \(x,y\) for the Euler classes of \(\gamma,\delta\).
For a single variable put
\(h(x)=\phi(x)/x,\ h_3(x)=h([3]_{F_R}(x))\).
Up to the degree cutoffs,
\begin{equation}\label{II:eq:cube}
 [3]_F(x)=vx^9+wx^{27}+O(x^{50}),\qquad
 h_3(x)=1+t_1v^2 x^{18}+2t_1v w_R x^{36}+O(x^{49}).
\end{equation}
For reproducibility the nonzero coefficients of \(h\)
through power \(48\) are
\[
\begin{array}{c|rrrrrr}
 m&0&1&4&7&10&13\\ \hline
 [x^{2m}]h&1&t_1&t_2&-vt_1^3&-vt_1^6&t_3
\end{array}
\quad
\begin{array}{c|ccc}
 m&16&19&22\\ \hline
 [x^{2m}]h&-vt_2^3&vt_1^3t_2^3&-vt_1^6t_2^3-wt_1^9
\end{array}
\]
These expansions follow recursively, by solving
\(\log(\phi(x))=\log_R(x)\) and
\(\log([3]_F(x))=3\log(x)\) coefficient by coefficient
before reducing. The script \texttt{formal\_group.py} performs
the rational recursions, checks integral coefficients and
checks \(\phi([3]_{F_R}(x))=[3]_F(\phi(x))\) in range.

The common rank-zero twist has transition
\(\prod_{\ell\in\mathscr D} h(c_1^R(\ell))^{-9}\).
It is \(1\) through total power \(48\). Indeed modulo \((3,u)\)
the four first Chern classes agree with
\(x,y,x+y,x-y\) through power four. For those four linear forms
the sums of the squares and the fourth powers both vanish.
Hence so does the second elementary symmetric function of the
squares. Since \(h(z)=1+t_1z^2+O(z^6)\), the unpowered product
starts with \(1\) and an error of order at least six. Taking
the inverse ninth power moves the error to order at least \(54\).
This proves equality of the two first-page complexes through
the required degrees. We will compare higher differentials
separately.

After the coordinate inversions, write \(e_{ij}^{ab}\) for
the homology vector dual to
\(x^{2i-a}y^{2j-b}\) times the Thom class at vertex \(ab\).
Here \(i\ge a,\ j\ge b\). The cohomology basis follows from
oddness of the inverse series and the extra sign on a conjugated
line. The swap interchanges \(i,j\) and \(a,b\) with sign
\((-1)^{ab}\). A word \(v^m w^n e_{ij}^{ab}[\theta_1|\dots|\theta_l]\)
uses nonconstant monomials in \(t_1,t_2,t_3\) of weights
\(1,4,13\) on its bars. It has
\[
 s=l+a+b,\qquad t/4=i+j+4m+13n+\sum_d\mathrm{wt}(\theta_d).
\]
Here are all parts of \(d_1\) after normalization.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=4pt]
\item The first face inserts on the left a bar given by the
nonconstant arrow part of
\[
 v^m w_R^n [x^{2(i-r)}y^{2(j-h')}]
 h(x)^{2r-a}h_3(x)^a h(y)^{2h'-b}h_3(y)^b
\]
at \(e_{r h'}^{ab}\). This is dual substitution on the Chern
classes with the extra Thom ratios, which follow by pulling
back along the two zero sections.
\item For the \(d\)-th bar substitute \(\theta_d(T_1,T_2,T_3)\)
with sign \((-1)^d\), retaining terms nonconstant on both new
arrows. The last unit insertion has no normalized term.
\item If \(a=0\), change it to \(1\) with sign \((-1)^l\),
decreasing \(i\) by \(4\) or \(13\) with respective left
multipliers \(v,w\). Retain outputs with \(i\ge1\).
For \(b=0\) use \(j\) in the same way with sign \((-1)^{l+a}\).
These are the dual Euler maps of \eqref{II:eq:cube}.
\end{enumerate}
No differential here changes whether a coordinate has index
zero. After the swap average there are three blocks, namely the
point, one copy of the positive axis, and the invariant mixed
block with both indices positive. The axis copy parametrizes
the orbit sum of the two axes.

\subsection{A bound in all degrees}\label{II:sec:bound}
We prove an estimate independently of the matrix algorithm.
In a fixed internal degree filter first by total cell index
\(i+j\). In every degree the leading coefficient of the
basis transport is one and corrections decrease this index.
The Euler maps also decrease it, since the linear coefficient
of the three-series is zero. For the remaining filtration
use the lexicographic order on total exponents of
\[
                 \ldots,v_n,t_n,v_{n-1},t_{n-1},\ldots ,
\]
starting at the highest level in range and summing each
\(t_n\)-exponent over all bars. A nonconstant correction
from a right unit or from a composite decreases this list.
Indeed the logarithm recursion gives \(v_n\) as the leading
coefficient term in the right unit, and \(t_n+s_n\) as the
leading arrow terms in the composite. All other terms have
lower indices, allowing \(t_n\) in a right unit. Pulling
the coefficients of a composite through earlier arrows does
not undo this decrease. Both filtrations are finite in
each internal degree and the swap respects them.

On the associated graded we have the usual cobar complex
for primitive polynomial letters \(t_n\), with the coefficient
monomials fixed. As a coalgebra it is a tensor product of
three-dimensional coalgebras with bases \(1,z,z^2\) for
\(z=t_n^{3^e}\). Indeed multiplication of the digit
monomials is a coalgebra isomorphism by the binomial formula
in characteristic three. The dual of one such factor is
\(k[h]/h^3\), normalizing the last basis element by a unit.
Its free resolution alternates multiplication by \(h\)
and \(h^2\), so its degree \(l\) cohomology has weight
\((3\lfloor l/2\rfloor+(l\bmod2))\mathrm{wt}(z)\).
Tensor these resolutions over \(k\). Only one letter has
weight one, and every other letter has weight at least three.
Thus the cost of \(l\) bars in quarter-degrees is at least
\(3\lfloor l/2\rfloor+(l\bmod2)\). The estimate passes to
the original complex by the finite filtrations.

Writing \(d=a+b\), we have \(s=l+d,\ i+j\ge d\). Hence every
possible nonzero group on page two satisfies
\begin{equation}\label{II:eq:bound}
                   t\ge 6s-2-2d,\qquad 0\le d\le2
\end{equation}
for some \(d\). At \((s,t)=(17,96)\) equality would require
\(a=b=i=j=1\) and no coefficient weight. The swap acts by
\(-1\) throughout this associated graded piece. Thus the
endpoint is absent in the averaged group.

\subsection{The required finite claims and their certificates}\label{II:sec:finite}
Use the block order \(0,1,2\) for the point, one axis, and the
invariant mixed block. Write \(d^-,d^+\) for the incoming and
outgoing first differentials at \((s,t)\). We need the following
three facts.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt]
\item At \((5,84)\) each block is one-dimensional on page
two. The mixed and point representatives below are generators.
\item At \((9,88)\) all three groups on page two vanish.
\item At \((13,92)\) each of the three groups on page two
is spanned by the indicated two products.
\end{enumerate}

Put \(t=t_1\) just in bar expressions. Juxtaposition of
brackets is concatenation. Use
\[
 B_j=[t^{3^j}|t^{2\cdot3^j}]+[t^{2\cdot3^j}|t^{3^j}],
 \qquad D_*=[t_2|t^3]-[t^4|t^3]-[t^3|t^4]+[t^6|t].
\]
The cocycles
\begin{equation}\label{II:eq:5gen}
        e_{44}^{00} B_1 B_0[t],\qquad
        v^2 B_1 B_0[t]
\end{equation}
are nonzero in the mixed and point blocks at \((5,84)\),
respectively. In the point expression the cell is \(e_{00}^{00}\).
The proposed spanning classes for \((13,92)\) are obtained by
appending \(B_0^5\) to the following cycles at \((3,32)\).
Here \(J_+=1+\mathrm{swap}\) includes the indicated fiber sign.
\begin{align*}
0:\quad &D_*[t],\quad v B_0[t],\\
1:\quad &e_{40}^{00}B_0[t],\quad e_{10}^{10}D_*,\\
2:\quad &J_+(e_{14}^{10} B_0),\quad
             J_+(e_{14}^{11}[t^3]-e_{13}^{11}[t_2]).
\end{align*}
Use the axis orbit convention in block \(1\).

Here is a certificate using only columns in the original
complex. The table is reproduced by \texttt{check\_raw.cpp}.
The columns \(r_-,r_+\) are exact ranks at \(s=5\) and
certified lower bounds for the two ranks at \(s=9,13\).
The last column \(c\) is the gain from adding the indicated
cycles to the independent columns used for \(r_-\).
\begin{center}
\begin{tabular}{ccrrrr}
\toprule
\((s,t)\)&Block&\(\dim C^{s,t}\)&\(r_-\)&\(r_+\)&\(c\)\\
\midrule
\((5,84)\)&0&51\,061&12\,269&38\,791&1\\
&1&137\,173&36\,732&100\,440&0\\
&2&192\,038&56\,658&135\,379&1\\
\midrule
\((9,88)\)&0&970\,799&429\,563&541\,236&0\\
&1&1\,848\,552&850\,974&997\,578&0\\
&2&1\,773\,743&858\,683&915\,060&0\\
\midrule
\((13,92)\)&0&1\,478\,087&881\,217&596\,868&2\\
&1&2\,309\,469&1\,404\,054&905\,413&2\\
&2&1\,618\,246&1\,020\,557&597\,687&2\\
\bottomrule
\end{tabular}
\end{center}
At \(s=5\) the calculation is ordinary sparse Gaussian
elimination on all raw columns. At \(s=9,13\) the essential
equality is
\[
 \dim C^{s,t}= r_- + c + r_+ .
\]
Indeed the columns counted in \(r_-+c\) are independent
cycles and \(\dim\ker d^+\le\dim C^{s,t}-r_+\). This proves
the two required spanning claims. A lower bound alone on
the incoming rank would not establish a nonboundary at \(s=5\).

We detail how to reproduce the rank certificates. Enumerate
\(a,b,i,j,m,n\) and the bar monomials subject to the grading
in Section~\ref{II:sec:arith}. At each bar of remaining weight
\(d\), allow weight \(j_0\) from one to \(d\) minus the
number of still later bars, and take every nonnegative triple
\((r,s',t')\) with \(r+4s'+13t'=j_0\). Keep a word exactly
when its final weight is exhausted. In block \(2\) one may
use coinvariants for the swap, since averaging identifies
them with invariants. Take the representative with
\((i,a)\le(j,b)\) lexicographically, applying the sign on a
swap. Discard fixed negative terms. This multiplies an orbit
sum by a unit when the two entries are distinct.
Compute the columns by the three formulas above. In ordinary
elimination add terms in the same row, scale a new pivot to
one, and subtract stored pivot columns until zero or a new
pivot occurs.

For the larger blocks the following selection speeds up
the same rank test. Use the digit letters of the preceding
subsection in order \(t_1^3,t_1,t_1^9,t_3,t_2,t_2^3\).
Sort letters within a bar in this order and read bars
from the right. A regular run consists of one letter with
multiplicities \(1,2,1,2,\ldots\) in consecutive bars.
Runs decrease in letter order. In scanning a word,
let \(p\) be the least letter of the current bar.
For the first bar or a smaller letter require one copy.
For the previous letter, with previous multiplicity \(h\),
require \(3-h\) copies if available. In every other case
mark the word as a potential pivot row and merge this bar
with its predecessor in the scan. When the required copies
exist, pass to the next bar if they exhaust the current one.
Otherwise mark the word as a selected column and split those
copies off on the right of this bar. The resulting word
is its proposed pivot. Words reaching the end are the
additional test words.

The program verifies directly for \emph{each} selected
column that the proposed row merges back, has nonzero
coefficient, and that all other potential pivot rows
occurring in this column are strictly earlier in a fixed
order. Earlier means smaller cell sum, then lower \(w\)
exponent, then lower total \(t_3,t_2\) exponents, then
lexicographically larger flattened digit list read from
the right with each bar internally sorted, then earlier
merger in the scan. These tests prove triangularity and
independence without a claim about the other columns.
For additional test columns, eliminate proposed pivot rows
with their actual columns and retain only test coordinates.
Apply ordinary elimination to the resulting short vectors,
then to the asserted spanning vectors in the incoming case.
Discarding unused coordinates can only weaken the certified
rank bound. All proposed rows used in reduction are checked
against their inverse column. The cycles are tested before
reduction.

An independent smaller computation is given by
\texttt{filtered\_square.py} and Appendix~\mbox{\ref{II:app:small}}.
The direct calculation suffices for the three claims.

\section{The fifth differential without the twist}\label{II:sec:untw}
At filtration zero take
\begin{equation}\label{II:eq:edge}
            g=v^3 e_{44}^{00}\in\mathscr E_1^{0,80}.
\end{equation}
Its two Euler components vanish. In either coordinate the
only possible nonconstant transport terms for index four
would have coefficients \(\binom61,\binom42,\binom23\).
All are zero modulo three, and the constant monomial has
no higher terms. Thus \(g\) is closed and has no incoming
differential. This holds as well over
\(T_8=(\C\mathrm P^8)^2\). We first treat \(\eta=0\).

\begin{lemma}\label{II:lem:fil}
The ordinary covering transfer \(t:Y_+\to\Sp\), followed by
collapse, admits a filtered lift \(L_\bullet\to T^E_\bullet(\Sp)\).
On the zeroth graded piece one can prescribe the class
\[
         e(x)e(y)\in E^0(T),\qquad e(x)=[3]_F(x)/x .
\]
\end{lemma}
\begin{proof}
For a covering the stable transfer exists also on the full
base. Take the family of finite sets of sheets and the map
from the constant sphere into the product of the spheres of
the sheets, with the identity in each coordinate. Finite
products are sums, so taking the colimit gives the covering
transfer. On a finite base the disk construction of
Section~\ref{II:sec:maps} agrees with this description by
adjunction to a labelled sheet. This also gives naturality,
the projection formula, and multiplicativity for products
of covers.

In one variable the transfer class in
\(E^0(BC)\subset E^*[[x]]/([3]_F(x))\) is annihilated by \(x\)
by the projection formula for a covering. The displayed
presentation follows from the circle-bundle sequence and
regularity of \([3]_F(x)\). The annihilator of \(x\) consists
of multiples of \(e(x)\), and multiplying \(e(x)\) depends
only on the constant of the multiplier. The transfer has
augmentation three, so it equals \(e(x)\). The product formula
for independent covering transfers now gives the asserted
factorization of the unit composite \(Y_+\to\Sp\to E\)
through \(C_{00}\). This argument uses the actual infinite
class, since the even projective-space calculation has the
power-series limit and the odd group of the base vanishes.

Choose a homotopy realizing this factorization. Taking fibers
gives the compatible lift \(L_1\to I\). Its restriction to
\(L_2=\Sigma^{-2}C_{11}\) has zero composite to \(E\sm I\).
Indeed \(E\sm L_2\) is a wedge of even suspensions of \(E\)
by its free basis and \(E\sm I\) has homotopy in degrees
\(-1\bmod4\) by the split unit on \(E\)-homology.
Adjunction into the \(E\)-module rules out any further
phantom term. A nullhomotopy therefore gives the required
lift \(L_2\to I^{\sm 2}\). This supplies a map of the full
three-stage filtrations to the Adams tower.
\end{proof}

Pair this lift with \(T^E_\bullet(Q)\) and use the Adams
pairing into \(T^E_\bullet(Q)\). Precompose with the average
on the source if needed. This is a map of filtered spectra
and hence acts on the fifth page. On words at \(C_{00}\)
it uses the above cohomology class on the degree-zero side
of the cup product. Concretely one evaluates on the basis
and transports that coefficient across the bars if the
endpoint convention requires it. For \(e_{44}^{00}\) the
coefficient is \(v^2\) modulo \((3,u)\), invariant across
every arrow. Equivalently the formula follows by using
the Alexander--Whitney product with a zero-cochain on the
last vertex. It sends \(g\) to \(v^5\) and sends the mixed
generator of \eqref{II:eq:5gen} to the nonzero point generator.
All these computations apply on page five by the internal
degree restriction.

For the untwisted square the two projections onto a single
circle bundle are filtered. For example forget the second
base coordinate in the vertices \(C_{00},C_{10}\) and send
\(C_{01},C_{11}\) to zero. Use the analogous maps interchanging
the variables and the augmentation. These maps can be used
on the full complex after the two inversion averages, with
the interchange summand included. In their targets the
point and the positive axis are separated on page two by
the same block calculation. Both projections kill \(g\).
Thus its fifth differential is confined to the mixed block.
That block is one-dimensional at the possible target, and
the transfer is injective on it. Since \(v^5\) is realized
on \(Q\), naturality proves
\begin{equation}\label{II:eq:d5u}
                        d_5 g=0\qquad(\eta=0).
\end{equation}

\section{A relative Thom construction}\label{II:sec:orient}

The equality \(3\,1_Q=0\) will enter through the following
criterion for the representation twist.
For a based connected CW complex \(K\), let \(F_2(K^3)\) consist of triples
with at least one coordinate equal to the basepoint. Introduce
an auxiliary group \(C\) of order three acting by cyclic
permutation, its complex character \(\lambda\), and
\(E^{(2)}\to B^{(2)}\) the principal cover of the lens two-skeleton.
In the next lemma \(C\)-spectra mean spectra with an action,
and equivariance can be read in the category of functors
from \(BC\) to spectra.

\begin{lemma}\label{II:lem:triple}
Let \(\zeta\) be a stable real bundle of virtual rank zero on
\(K\), with a fixed trivialization at the basepoint. Suppose
\(A_0\) is based and connected, with a based map \(f:A_0\to K\).
Assume that the diagonal map
\[
 E^{(2)}\times A_0\longrightarrow K^3,\qquad
 (e,x)\longmapsto(f(x),f(x),f(x))
\]
admits a \(C\)-homotopy into \(F_2(K^3)\), constant at the
basepoint of \(A_0\). Then the boundary
\[
   \partial:(A_0^{3f^*\zeta}/\Sp)\longrightarrow\Sigma\Sp
\]
is divisible by three. If \(H_0\) is a finite spectrum with
\(3\,1_{H_0}=0\), there exists a map of stable families
\begin{equation}\label{II:eq:norm}
       H_0\longrightarrow H_0\sm\Sp^{3f^*\zeta}
\end{equation}
over \(A_0\) equal to the identity at the basepoint.
\end{lemma}

\begin{proof}
Let \(T=K^\zeta\) with bottom \(\Sp\).
The Thom spectrum \(T_2\) of the external sum on \(F_2(K^3)\)
is the union in \(T^{\sm3}\) of the products with at least
one bottom factor. Take the union by homotopy pushouts.
The quotient \(T_2/\Sp\) has a two-step filtration whose
pieces are induced from the identity group, one orbit for
the terms with one reduced factor and one orbit for those
with two. This follows from the cubical filtration of the
three bottom inclusions. A reduced factor here is \(T/\Sp\).

The Euler map \(a_\lambda:\Sp\to S^{\lambda_{\R}}\)
annihilates this quotient under smash product. To see this
write \(a:\Sp\to D_C=\cof(C_+\to\Sp)\).
It is null after forgetting the action, hence kills any
induced spectrum after smashing. For a two-step extension,
\(a\) on the extension is zero on the first piece and hence
factors through the last piece, on which the second \(a\)
is zero by naturality. Thus \(a^{\sm2}\) kills \(T_2/\Sp\).
The cofiber of \((C*C)_+\to\Sp\) is \(D_C^{\sm2}\),
by the pushout description of the join. A \(C\)-map
\(C*C\to S(\lambda)\) exists by extending from vertices
along free orbits of edges into the connected circle.
It follows that \(a_\lambda\) factors through \(a^{\sm2}\).

There is a \(C\)-map
\[
             E^{(2)}_+\sm A_0^{3f^*\zeta}\longrightarrow T_2
\]
whose restriction on bottoms is collapse of \(E^{(2)}\).
Indeed along the diagonal the cyclically permuted bundle
is the tensor product with the real regular representation.
The regular bundle over \(B^{(2)}\) is an oriented real
three-plane with \(w_2=0\), hence is trivial on this
two-complex. Use one trivialization for the positive and
negative parts of the virtual bundle. On the bottom they
cancel. Transport along the assumed relative homotopy and
then take Thom spectra. This proves the assertion, including
the bottom identification.

Set \(W_0=A_0^{3f^*\zeta}/\Sp\). Naturality of the bottom
boundary and the Euler vanishing show that
\[
 E^{(2)}_+\sm W_0\xrightarrow{\mathrm{coll}\sm\partial}
     \Sigma\Sp \xrightarrow{\Sigma a_\lambda}
     \Sigma S^{\lambda_{\R}}
\]
is equivariantly null. To interpret this map, identify maps
out of the free parameter with sections of the associated
family of mapping spectra on \(B^{(2)}\). Trivialize the
character plane stably there, possible by adjoining one
real line as above. Under the identification the displayed
class is the smash of \(\partial\) with the ordinary stable
Euler section \(B^{(2)}_+\to S^2\). This section vanishes
on the point and has ordinary Euler class a generator of
\(H^2(B^{(2)};\Z_{(3)})=\Z/3\). Since the reduced complex
is \(\Sigma M\), its stable class is a unit times the
suspension of \(p_M\). Thus \(p_M\sm\partial=0\) and the
Moore sequence, now contravariant in the source, gives
\(\partial\in3[W_0,\Sigma\Sp]\).

Apply this assertion to \(-\zeta\). The boundary smashed
with \(H_0\) is zero, so the identity extends to
\(H_0\sm A_0^{-3f^*\zeta}\to H_0\). By the colimit description
of Thom spectra \cite[equation~(2.26)]{ABGHR}, this is a
map from the family to a constant family. Moving the
invertible sphere to the other side gives \eqref{II:eq:norm}.
The construction requires no multiplication on \(H_0\).
\end{proof}

\subsection{A family over a product of two finite bases}
Write \(T_m=(\C\mathrm P^m)^2\). We claim there is a stable
family on \(T_{10}\)
\begin{equation}\label{II:eq:tau}
             \mathcal T:Q\longrightarrow Q\sm S^\xi
\end{equation}
equal to the identity at the basepoint. Set
\(X'=\gamma_{\R}-2,\ Y'=\delta_{\R}-2\). By the tensor product
identity for two underlying real planes,
\[
 \xi=3\zeta,\qquad \zeta=-9(X'+Y')-3X'Y'.
\]
Let \(J\) assign the local stable sphere family, and let
\(\psi\) square the two characters. Then \(J\psi=J\) on the
polynomials in use, by decomposition into character planes
and the degree-two fiber map on each plane. With
\(p=X'^2+Y'^2-X'Y'\), the identity
\(\psi X'=4X'+X'^2\) and its counterpart for \(Y'\) give
\[
 \zeta=3p-3(\psi-1)(X'+Y'),\qquad
 J(5\zeta)=J(15p)=J(16p-\psi p).
\]
Expanding the last polynomial gives
\begin{equation}\label{II:eq:pol}
  -8(X'^3+Y'^3)-X'^4-Y'^4+4(X'^2Y'+X'Y'^2)+X'^2Y'^2 .
\end{equation}

The spherical classes from this finite simply connected base
form a finite three-group. Indeed one lifts the classifying
maps to the simply connected cover of \(B\GL_1(\Sp)\), whose
homotopy groups in degrees \(i\ge2\) are the finite local
groups \(\pi_{i-1}\). By an integer inverse to ten in this
group we may realize \(J(\zeta)\) by an integral combination
of the doubled monomials of \eqref{II:eq:pol}.
Each contains \(2X'^r\) or \(2Y'^r\) with \(r\ge2\).
For example the complexification of \(X'\) is
\((\gamma-1)(1-\gamma^{-1})\), of filtration at least four.
The power \(r\ge2\) vanishes on \(\C\mathrm P^3\) and realification
after complexification is multiplication by two. Thus the
integral doubled factor descends to
\(K_1=\C\mathrm P^{10}/\C\mathrm P^3\).
The monomial on the product descends to
\(K_1\sm(\C\mathrm P^{10})_+\) by the reduced exterior product,
with coordinate order adjusted as needed.

For the quotient map on that one factor the parametrized
diagonal compresses into \(F_2(K_1^3)\). The complement in
the CW pair starts in dimension \(24\), while the free
source has dimension at most \(20+2\). More explicitly,
use relative cellular approximation on one cell in each
free orbit, since the relative homotopy groups vanish
through that dimension. Keep the second factor duplicated
in the three outputs and apply the smash quotient in each.
The compressed triple has a basepoint entry, and the
homotopy is relative to the chosen product basepoint.
Apply Lemma~\ref{II:lem:triple} to each monomial, with either
sign, and compose the families after smashing with the
other factors already obtained. This gives \eqref{II:eq:tau},
using the spherical equivalence at the end with normalized
bottom. We can average in the mapping group over \(T_{10}\)
by the eight symmetries. They act with bottom degree one
in the rank-zero twist, so normalization is preserved.

\subsection{The induced first-page map}
By adding the extra cube bundles to \eqref{II:eq:tau} and taking
Thom spectra we get a map of squares with \(Q\) coefficients.
It gives a map of the total towers, since the Adams stage
adds \(I^{\sm i}\) to every \(Q\)-vertex. On \(E\)-homology
the map is cap product by a single polynomial \(P(x,y)\)
over \(B/(3,u)\), constant term one, in the Thom coordinates
at every vertex. Here are two ways to see the required
compatibility. At vertex \(00\) the family map commutes with
the base diagonal, hence is linear over cap products. Dualizing
the finite free basis over \(B/(3,u)\) makes the map multiplication
by \(P\). For the other vertices, after smashing with \(E\)
the complex Thom equivalence trivializes each extra line as
a family of suspended \(E\)-modules. This equivalence comes
from the Thom class by the family adjunction and is an
equivalence on each fiber. Tensoring the map of \(E\)-module
families with those lines therefore gives the same map
up to the common suspension in Thom coordinates. No product
on \(Q\) is involved.

By degrees and the two inversion symmetries we have
\[
 P=1+v P_8(x,y)+v^2 P_{16}(x,y)
                 \pmod{x^{11},y^{11}},
\]
where the subscripts indicate homogeneous polynomial degree
and both exponents are even. The comodule condition forces
\(P(\phi(x),\phi(y))=P(x,y)\) in this truncation. Indeed the
right unit fixes \(v\) and the transition of \(\xi\) was shown
to be one through total power \(48\).

In degree ten the coefficient of \(t_1\) shows
\[
                (x^3\partial_x+y^3\partial_y)P_8=0 .
\]
It first kills \(x^8,y^8\), then leaves only a multiple of
\(x^6y^2+x^4y^4+x^2y^6\). The coefficient of
\(t_1^3x^{10}y^4\) on substitution kills that multiple,
since \(\binom43=1\bmod3\) and \(\binom62=0\bmod3\).
For \(P_{16}\) the coefficient of \(t_1 x^{10}y^8\)
is eight times the coefficient of \(x^8y^8\), the other
possible contribution having factor six. This forces it to
vanish. It is the only monomial of \(P_{16}\) that could
survive on \(T_8\). We have proved
\begin{equation}\label{II:eq:cap}
                     P|_{T_8}=1.
\end{equation}
The use of \(T_{10}\) gives the last two coefficient equations
before restricting.

\subsection{Passing the differential back to the twisted square}
Start with the untwisted square on \(T_8\), and the class
\(g_8=v^3 e_{44}^{00}\) there. One map goes to the full
untwisted square by inclusion. The other first uses
\eqref{II:eq:tau} restricted to \(T_8\), then includes into the
full twisted square. In both cases apply the averaging
idempotents at source and target. These maps are identical
on page one through internal degree \(84\) under the
coordinate identification, by \eqref{II:eq:cap} and the
transition calculation. They are therefore identical on
page five in the two bidegrees in question.
Both send \(g_8\) to \(g\). By naturality the two images of
\(d_5g_8\) agree. The first image is zero by \eqref{II:eq:d5u}.
This proves
\[
                  d_5g=0\qquad(\eta=\xi).
\]
We did not have to decide the differential on the finite
source itself.

\section{Realization of the plane class}\label{II:sec:plane}

The possible length-nine target vanishes by
Section~\ref{II:sec:arith}. We now eliminate the length-thirteen
target in the twisted tower. The Adams class of \(b=\beta_1\)
on the sphere reduces to \(B_0\) up to a unit. For instance,
take \((\eta_R(v)-v)/u=t_1^3-u^2t_1\) modulo three and use
the integral connecting cocycle for multiplication by three.
The differential of \(t_1^3-u^2 t_1\) divided by three
reduces modulo \((3,u)\) to \(-B_0\). This is nonzero in
cohomology, since at weight three the only possible one-bar
boundary there is from \(t_1^3\), primitive modulo three.
There are no later incoming or outgoing differentials for
this sphere class in \((2,12)\) by sparseness and minimum
bar degree. It thus represents a generator in \(\pi_{10}\).

Use the ordinary Adams tower on the function spectrum
\(F(Q,Q)\). Evaluation on the \(Q\)-factor acts on the total
tower of \eqref{II:eq:ss} by the Adams pairing, leaving the
geometric square in place. The unit \(\Sp\to F(Q,Q)\)
recovers the sphere action. In particular the right cup
product with the image of \(b^5\) in bidegree \((10,60)\)
is the operation of appending \(B_0^5\) on our second page,
up to a unit. This follows from the normalized cup product
with the sphere cochain as the last ten bars. Its coefficients
after reduction are scalars and the reduction ideal is invariant.

The unit image of this class is zero by page eleven.
Indeed the sphere product represents the corresponding
filtration symbol of the actual product. Its image cannot
support an outgoing differential while it exists, by naturality
from that product. The actual map on \(Q\) is zero by
\eqref{II:eq:b5}. Strong convergence, valid also for the finite
spectrum \(F(Q,Q)\), forces the symbol to be zero at infinity,
and there is no incoming differential of length greater than
ten into filtration ten. This reasoning also covers earlier
vanishing of the product.

Each of the six shorter factors in \((3,32)\) has no incoming
differential from page five onwards and has no possible
outgoing target in lengths five and nine by \eqref{II:eq:bound}.
Consequently the products spanning \((13,92)\) either
disappear earlier or are zero by page eleven. More explicitly,
the two factors of each product are cycles at each successive
page up to that point, allowing zero as a factor if it has
become a boundary. Their products represent the succeeding
images. Hence \(\mathscr E_{13}^{13,92}=0\).

For later targets \(s\ge17,\ t=79+s\), inequality
\eqref{II:eq:bound} leaves only the excluded endpoint \((17,96)\).
Thus \(g\) survives. By strong convergence and the edge
description we have an actual \(h:S^{80}\to Q\sm X_P\)
whose image at the zeroth vertex in \(E\)-homology is \(g\).
The twisted transfer class is \(e(x)e(y)\) times the rank-zero
Thom class on \(BP\). In fact that Thom class pulls back to
the normalized trivialization on the principal cover by the
character decomposition, and the formula follows from the
projection formula. Pairing at \(e_{44}^{00}\) gives
\(v^3v^2=v^5\). This proves \eqref{II:eq:plane} for the
genuine underlying transfer used below.

\section{A genuine map for each plane}\label{II:sec:maps}

\subsection{The plane lift and the last cyclic factor}
We use the following disk model for a finite principal cover
over a trivial base. Embed its sheets equivariantly in a finite
sum of regular representations by local labellings and a
partition of unity. Over a compact base choose a uniform
positive radius so that the disks are disjoint in each fiber.
Record the sheet, translate its disk center to the origin,
identify the interior radially with the auxiliary representation,
and collapse the complement. One may carry along any bundle
pulled back from the base. Desuspension gives the genuine
transfer. On forgetting this is the ordinary covering transfer.
Choices are compatible after stabilization, by moving two
embeddings into orthogonal summands and interpolating.

Apply this construction on a finite subcomplex \(B_0\) of
\(BP\) supporting \(h\). Let \(\mathcal W_P\) be the associated
\(W_P\)-bundle. Choose \(\nu\) with
\(\nu\oplus\mathcal W_P\cong\underline{\R}^m\).
On the principal cover \(\widehat B_0\), the pullback of
\(\mathcal W_P\) identifies with the diagonal \(W_P\)-bundle.
The representative of \(h\) has form
\(h^\nu:S^{m+2}\to Q\sm B_0^\nu\).
Give this map trivial action and use the composite
\[
\begin{aligned}
 S^{m+2}\sm S^{W_P}
 &\longrightarrow Q\sm B_0^\nu\sm S^{W_P}\\
 &\longrightarrow Q\sm\widehat B_0^{\,q^*\nu}\sm S^{W_P}
   \ \cong\ Q\sm(\widehat B_0)_+\sm S^m
   \longrightarrow Q\sm S^m .
\end{aligned}
\]
The first map uses \(h^\nu\), the second the genuine transfer
for \(q:\widehat B_0\to B_0\), and the last one collapses
the base. Desuspending in the complete universe gives
\[
 \Lambda_P:S^{W_P+2}\longrightarrow Q,\qquad
 V_5=\res_e^P\Lambda_P,\qquad h_E V_5=v^5
\]
by \eqref{II:eq:plane}. In particular \(V_5\) now denotes this
actual underlying map, without fixing any higher-filtration
choice of a realization. Define
\begin{equation}\label{II:eq:AP}
 A_P=\Sigma^{-2}(p_Q\Lambda_P):S^{W_P}\longrightarrow\Sigma^3 M,
 \qquad \wt\beta=\Sigma^{-5}(p_Q V_5)\in\pi_{75}M .
\end{equation}
Here and below a nonequivariant spectrum as target of a
genuine map means its inflation with trivial action.

Fix \(0\ne\lambda:G\to k\), take \(P=\ker\lambda\), and
split \(G=P\oplus D_0\) using \(\lambda\) to identify
\(D_0\) with \(C_3\). Denote the real regular representations
by \(\rho_P,\rho_{D_0}\), inflated along the projections.
We have the equality of virtual representations
\begin{equation}\label{II:eq:Delta}
 W'= \infla W_P=9\rho_P-3,\qquad
 \Delta=W-W'=\rho_P\otimes 3(\rho_{D_0}-3).
\end{equation}
Choose oriented identifications in the original grading
throughout.

Let \(B_4=(BD_0)^{(4)}\) be the usual lens four-skeleton with
cover \(q_4:\widehat B_4\to B_4\), and \(\chi_0\) the faithful
character. The real class \(X_0=(\chi_0)_{\R}-2\) satisfies
\(X_0^2=-3X_0\) by the representation ring identity.
Its stable oriented bundle is trivial over the three-skeleton,
since \(w_2=0\) (the classifying plane comes from \(BC_3\))
and these are the only obstructions in this dimension.
Thus \(X_0^2=0\) on the four-skeleton by the multiplicative
skeletal filtration. Choose an oriented stable framing of
\(3X_0\). Pull it to the cover and tensor with \(\rho_P\),
retaining the \(P\)-action. Adding copies of \(\rho_P\)
realizes the stable isomorphism equivariantly. We obtain
\begin{equation}\label{II:eq:k}
 k_G:(B_4)_+\sm S^\Delta
      \xrightarrow{q_{4,G}^!\sm1}(\widehat B_4)_+\sm S^\Delta
      \longrightarrow S^0 ,
\end{equation}
where \(G\) acts on the cover through \(\lambda\), and the
last map uses the framing followed by collapse.

The reduced stable splitting at three is
\[
            (B_4)_+\simeq S^0\vee\Sigma M\vee\Sigma^3M.
\]
Indeed inversion acts by \(-1\) on both \(a_1\) and
\(b_2=\beta a_1\) in
\(H^*(BD_0;k)=\Lambda(a_1)\otimes k[b_2]\)
\cite[Examples~2.43 and 3E.2]{Hat}. Cells \(1,2\) are
negative, cells \(3,4\) positive. The even-cell boundaries
are multiplication by three. Use the two idempotents on
the skeletal cofiber sequences, with a separate basepoint
splitting. Fix the inclusion \(f_4:\Sigma^3M\to (B_4)_+\)
and projection \(q_+:(B_4)_+\to\Sigma^3M\) of the last
summand, choosing the degree-three homology generator
dual to \(a_1 b_2\). This generator is unchanged by inversion.

In the original group define
\begin{equation}\label{II:eq:x}
 \boxed{\quad x_\lambda =
 k_G\big((f_4\circ\infla A_P)\sm 1_{S^\Delta}\big)
                 :S^W\longrightarrow S^0 .\quad}
\end{equation}
Inflation along the projection and stabilization take place
in the given complete universe. It factors through a spectrum
with a cover factor having no full \(G\)-fixed points, whence
\(x_\lambda\in K_3\). It is killed by three already in
\(M_3\), by the factor \(\Sigma^3 M\).

\subsection{The kernel plane}
As a \(P\)-map the second arrow of \eqref{II:eq:k} can use the
constant framing of the zero virtual representation.
Indeed the difference on \(\widehat B_4\) before tensoring
is an oriented stable change of frame. This cover is homotopy
equivalent to \(S^4\vee S^4\). In the lens model it consists
of three four-disks with common boundary \(S^3\). Thus the
change is stably null locally at three, by complexification
and realification with composite two and
\(\wt K^{-1}(S^4)=0\) by Bott periodicity \cite{Bott}. In fact
\(\pi_4(\mathrm{SO})=0\) stably. A stable nullhomotopy can
be tensored with \(\rho_P\), preserving equivariance.
The restricted covering transfer is the inflated ordinary
transfer since \(P\) acts trivially on the cover. It follows
that \(\res_P^G x_\lambda\) is the composite of \(A_P\)
with the inflated \(t_{q_4}f_4:\Sigma^3M\to\Sp\).
Now
\[
 [\Sigma^3M,\Sp]=k\{\Sigma^{-1}(p_M a)\},
\]
by \(\pi_4=0,\ \pi_3=k\) and the bottom Hopf class.
The composite of this generator with \(A_P\) is zero by
\((\Sigma a)p_Q=0\) in the defining cofiber sequence.
Consequently
\begin{equation}\label{II:eq:Pzero}
          \res_P^G x_\lambda=0,\qquad \eps[x_\lambda]=0.
\end{equation}

\section{The restriction to a transverse line}\label{II:sec:cyclic}
Fix a line \(L\), write \(\chi\) for one of its faithful
complex characters, and put
\[
 Y_L=BL,\qquad W_L=W|_L=24+27\chi_{\R},\qquad
 \xi_L=78-W_L=27(2-\chi_{\R}),\qquad X_L=Y_L^{\xi_L}.
\]
Only the full isotropy group is left after removing the
free orbits. The Adams isomorphism on the free piece
\cite[Main Theorem~1.7]{RV} and geometric fixed points
on the remaining piece give the exact sequence
\[
 \pi_{25}\longrightarrow\pi_{78} X_L
       \xrightarrow{j_L} T_L\longrightarrow\pi_{24}.
\]
Both ends vanish by \cite[Table~1]{IWX}. The bottom inclusion
gives \(\mtr_e^L\) by the transfer of one free orbit.
We fix the orientation by this convention. In the next
two sections the positive cyclic class is compared with
that bottom term.

Suppose \(\lambda|_L\ne0\). Then \(q_4\) is a principal
\(L\)-cover via this isomorphism, classified by a map
\(B_4\to BL\). On \(B_4\) the associated \(W'|_L\)-bundle
is stably trivial. Indeed it is constant if the projection
of \(L\) to \(P\) is zero, and otherwise its rank-zero
part is \(27X_0\). Choose an oriented stable trivialization
and use for \(\Delta|_L\) the one in \eqref{II:eq:k}.
Together they trivialize the pulled-back \(W_L\). Let
\[
                  \iota:(B_4)_+\longrightarrow X_L
\]
be the Thom inclusion using the resulting identification.
An oriented frame at the point can always be chosen
compatibly with the original \(W\). Define
\[
 g_L(V_5,\iota)=
 \iota f_4(\Sigma^3\wt\beta):S^{78}\longrightarrow X_L .
\]

\begin{proposition}\label{II:prop:line}
For the map \eqref{II:eq:x} and every transverse line,
\[
      j_L^{-1}\res_L^G x_\lambda
            \equiv g_L(V_5,\iota)
          \pmod{\im(\pi_{78}\longrightarrow\pi_{78}X_L)} .
\]
The family information in \(\infla A_P\) over \(B_4\)
does not alter this congruence.
\end{proposition}

\begin{proof}
On the free cover, pull back the restricted map
\(\infla A_P\) and descend to \(B_4\). Using the chosen
trivialization of \(W'|_L\), it gives a family
\[
 \mathcal A:(B_4)_+\sm S^{78}\longrightarrow\Sigma^3 M .
\]
In a stable representative any auxiliary representation
suspending both sides becomes the same associated sphere
bundle on both sides, so can be cancelled in the category of
families. At the chosen point the map of fibers is
\(\Sigma^3\wt\beta\). These assertions use only the restriction
of the original genuine map to a free base.

Write \(B=(B_4)_+\) temporarily and let \(DB=F(B,\Sp)\).
The adjoint of the family is
\(\mathcal A^\sharp:S^{78}\to DB\sm\Sigma^3 M\).
Before applying \(\iota\), the free term of the restricted
composite is represented by
\begin{equation}\label{II:eq:contract}
 S^{78}\xrightarrow{\mathcal A^\sharp}DB\sm\Sigma^3 M
    \xrightarrow{1\sm(\mathrm{diag}\,f_4)}
        DB\sm B\sm B
    \xrightarrow{\operatorname{ev}\sm 1} B .
\end{equation}

Here is a verification using finite duality and the free
Adams map. Temporarily let \(Z=S^{-W'|_L}\) and write
\(d:\Sp\to B\sm Z\) for the adjoint in the representation
grading of the composite \(f_4\infla A_P\) restricted to \(L\).
Let \(d^\vee:DB\to Z\) be its dual in the \(B\) variable.
Before using the framing for \(\Delta\), the transfer
of \(d\) with its free support retained is exactly
\[
 \Sp\xrightarrow{\operatorname{coev}} DB\sm B
 \xrightarrow{1\sm q_4^!} DB\sm(\widehat B_4)_+
 \xrightarrow{d^\vee\sm1} Z\sm(\widehat B_4)_+.
\]
This follows from the duality identities by commuting the
two maps on distinct factors. For the first two arrows the
inverse of the free Adams isomorphism gives ordinary
coevaluation in \(DB\sm B\). Indeed the Adams map for a
principal cover with a constant coefficient is the sheet
transfer with free support retained. Its description by
induction and coinduction identifies it with the identity
on each labelled sheet. Concretely the adjoint projects the
disk transfer onto that sheet, translates its center to the
origin and increases the radius to infinity. The resulting
identity homotopy holds over the whole cover and is compatible
with stabilization. This argument applies with coefficient
\(DB\) by duality or finite cell induction.

The last arrow descends under the Adams isomorphism by
naturality in \(Z\). Write \(Z_{\rm fr}=S^{-78}\) for the
trivialized fiber and let \(d_{\rm fam}^\vee:DB\sm B\to
Z_{\rm fr}\) denote the family of \(d^\vee\) in that frame.
The induced map on orbits is
\[
 DB\sm B\xrightarrow{1\sm\mathrm{diag}} DB\sm B\sm B
 \xrightarrow{d_{\rm fam}^\vee\sm1} Z_{\rm fr}\sm B .
\]
Indeed the original arrow acts over each point and retains
the point, which is exactly the displayed diagonal formula
on the colimit. The dual \(DB\) in \(d_{\rm fam}^\vee\)
evaluates on the label produced by \(f_4\), while the
parameter for the family is the first copy of the diagonal.
Equivalently both formulas contract the two inputs of the
pairing \(DB\sm B\to\Sp\) after applying
\(1\sm\mathrm{diag}:DB\sm B\to DB\sm B\sm B\)
to the family adjoint of \(d\). This is the coevaluation
identity, with the two copies of the parameter interchanged
using cocommutativity of the diagonal. The inverse framing
of \(\Delta|_L\) now completes the framing of \(W_L\) used
in \(\iota\). Shifting by \(78\) gives \eqref{II:eq:contract}.

To project \eqref{II:eq:contract} by \(q_+\), split \(\mathcal A\)
into its constant fiber and a reduced family. The constant
term gives \(\Sigma^3\wt\beta\) since \(q_+ f_4=1\).
Write \(r_B:B\to\wt B\) for projection to the reduced
summand. The other term uses the stable map
\begin{equation}\label{II:eq:zero-diag}
     (r_B\sm q_+)\mathrm{diag}\, f_4:
             \Sigma^3M\longrightarrow\wt B\sm\Sigma^3 M.
\end{equation}
The target begins in dimension four. Maps from \(\Sigma^3 M\)
are its \(\pi_4\) modulo three, detected by degree-four
cohomology over \(k\) by the stable Hurewicz theorem.
The sole product in that degree pulls back by the diagonal
to \(a_1(a_1b_2)=0\). Thus \eqref{II:eq:zero-diag} is zero.
The other reduced component of \eqref{II:eq:contract} belongs to
\(\pi_{77}M=0\), since \(\pi_{76}=\pi_{77}=0\)
\cite[Table~1]{IWX}. What remains, apart from the displayed
positive component, comes from the bottom. This proves the
claim.
\end{proof}

\section{An extension vanishing on the twelve transfer columns}\label{II:sec:ext}
For this section write \(X=X_L\), \(\xi=\xi_L\), and
\(g_L=g_L(V_5,\iota)\). Revert to \(B=E_*,\ \Gamma=E_*E\).

Use \(H^{s,t}(U)=\operatorname{Ext}^{s,t}_{\Gamma}(B,U)\).
Extend the twist to \(27(2-\gamma_{\R})\) over
\(\C\mathrm P^\infty\). The sphere bundle of \(\gamma^3\)
gives \(BL\) and hence, after Thom suspension, the fiber
sequence with zero section as in Section~\ref{II:sec:square}
in one variable. The Euler map on \(E\)-homology is
injective on the positive-index span of the first vertex
by triangularity with diagonal three. Its kernel is the
bottom copy of \(B\). In particular \(E_{78}X=0\).
Consequently every actual map \(S^{78}\to X\) has a natural
additive invariant
\[
       e_X:\pi_{78}X\longrightarrow H^{1,79}(E_*X).
\]
It is the extension in \(BP\)-homology of the mapping cone,
with quotient \(\Sigma^{79}B\). Choosing a lift of the top
generator gives its normalized cobar cocycle. Changing the
lift adds a coboundary. Naturality and additivity follow from
pullback and pushout of extensions along diagonal and fold.
No survival claim for an arbitrary element of \(H^{1,79}\)
will be used.

For the odd part \(U_o=(E_* X)_{\rm odd}\) use the Thom
identification with the module on \(z_i\) of degrees
\(2i-1\). The relations are
\begin{equation}\label{II:eq:relations}
   \sum_{r=0}^{i-1} a_r z_{i-r}=0,\qquad
   [3]_F(x)=\sum_{r\ge0}a_rx^{r+1},\qquad
   a_0=3,\ a_1=0,\ a_2=-8u .
\end{equation}
Indeed the dual map on the positive basis of the projective
space is triangular with diagonal three, hence injective.
Reducing this free presentation modulo three, a kernel vector
with highest index \(j\ge3\) is impossible because the highest
target coefficient would be \(-8u\) times its leading coefficient.
The first two basis vectors give the whole kernel. By the
connecting map we obtain
\[
               U_o[3]=(B/3)\{z_1,z_2\}.
\]
The map \(\iota f_4\) gives the primitive \(z_2\) up to a unit, which
we absorb in the normalization. This follows already by reduction
to ordinary degree-three homology.

The extension of \(\wt\beta\) is the connecting class
of \(v^5\) for multiplication by \(u\) on \(B/3\). Indeed the
fiber of \(S^{80}\to Q\to\Sigma^5M\) is the homotopy pullback
of \(M\to Q\) along \(V_5\). Its short exact sequence is the
pullback of the multiplication sequence, by comparison of
kernel and quotient. Desuspending that fiber once gives
the cone of \(\Sigma^3\wt\beta:S^{78}\to\Sigma^3 M\).
Push the extension forward by \(\iota f_4\).
With \(d_0=\eta_R-\eta_L\), a cochain for \(e_X(g_L)\) is therefore
\begin{equation}\label{II:eq:q5}
  C_5 z_2,\qquad C_5=\frac{d_0(v^5)}{u}\pmod3,\qquad
  C_5\bmod u= 5v^4 t_1^3 .
\end{equation}
The division is in \(B/3\) cobar terms, where \(u\) is regular
and primitive. The last equality uses
\(\eta_R v=v+u(t_1^3-u^2t_1)\bmod3\)
from \cite[Theorems~4.1.18 and 4.1.19]{Rav}.

\begin{lemma}\label{II:lem:adams}
The group \(H^{1,79}(E_*X)\) is killed by three and
\(e_X(g_L)\ne0\).
\end{lemma}
\begin{proof}
Use the stable multiplicative Adams operation \(\Psi=\psi^4\)
of \cite[Definition~2 and Lemma~3]{GW}.
On coefficients of degree \(2j\) it is \(4^j\).
We spell out its effect on the odd module and on the cocycle
condition.

First, in the untwisted circle-bundle presentation the action
on \(E_{2r-1}(BL)\) is \(4^r\).
On the base take the fourth-power map and on the total
circle bundle take the fourth power in the fibers, extending
radially to the disk. This induces the identity up to homotopy
on \(BL\), since it acts by \(4\) on \(L\).
For the base and the Thom space of the cube line, the
fourth-power pullback of a cohomology class in degree \(2j\)
equals \(4^j\Psi\) of that class. This follows from
\(\Psi(x)=[4]_F(x)/4\) and the coefficient action.
For the Thom class it suffices to pull back by the zero
section since \([3]_F(x)\) is regular. Pairing with the free
homology bases, the fourth-power map after \(\Psi\) on
degree \(2r\) homology is \(4^r\). Apply the connecting map
of the circle bundle to get the odd formula.

For the rank-zero Thom class \(U_\xi\) on \(BL\), put
\(e=[3]_F(x)/x\), with the quotient formed before pullback.
Then \(xe=0\), \([4]_F(x)/x=1+e\), and
\[
       \Psi U_\xi=U_\xi\left((1+e)/4\right)^{-27}.
\]
The second equality follows by expanding \(F(x,[3]_F(x))\)
before pullback. The cap action of \(e\) on the odd module
is zero by \eqref{II:eq:relations}. The Thom identification
therefore gives \(\Psi=4^{r-27}\) in degree \(2r-1\) on \(X\).

Apply \(\Psi\) on every \(BP\) factor in the unnormalized
cosimplicial complex. On cooperations in degree \(2j\) it
acts by \(4^j\) since rationally the two units generate the
cooperations and the integral module is torsion-free.
In internal degree \(79\) the total action on one-cochains is
thus \(4^{40-27}=4^{13}\), by the flat tensor description.
On first cohomology it acts as the identity. To see the last
claim directly, a one-cocycle \(C\) on two factors satisfies
\(C_{02}=C_{01}+C_{12}\) on three factors, with subscripts
denoting insertions of units. Evaluate this equation first
at the three factor maps \((i_0,i_0\Psi,i_1\Psi)\), then at
\((i_0,i_1,i_1\Psi)\) into the two target factors. Here
\(i_j\) inserts into factor \(j\), and repeated factors use the
multiplication of \(BP\). The left sides coincide. The two
mixed terms are the two insertions of the zero-cochain
obtained by multiplying the factors of \(C\) after applying
\(\Psi\) on the second. The difference between the total
action and the identity is their coboundary, up to sign.
This argument only uses the unital multiplication in the
homotopy category. Since \(4^{13}-1\) is three times a unit,
the first conclusion follows.

If \(C_5 z_2=d_0 m\) with \(m\in E_{79}X\), evaluate the
two factors by multiplying after applying \(\Psi\) on the
second. The left side is zero. In fact multiplying the
evaluation of \(C_5\) by \(u\) gives the evaluation of
\(d_0(v^5)\), zero modulo three, and \(u\) is regular on
\(B/3\). Primitivity of \(z_2\) preserves this evaluation.
The right side gives \(\pm(4^{13}-1)m\), so \(3m=0\).
By \eqref{II:eq:relations} and degrees this means
\(m=g z_2\) with \(g\in (B/3)_{76}\).
Flatness of \(\Gamma\) makes the induced inclusion on cochains
injective. Thus we would have \(C_5=d_0g\) over \(B/3\).
Every monomial of \(g\) is divisible by \(u\) since
\(4b+13c=19\) has no nonnegative integral solutions.
After reducing by \(u\), \eqref{II:eq:q5} contradicts this equality.
\end{proof}

The value in \eqref{II:eq:q5} is uniform for all the choices
in Proposition~\ref{II:prop:line}. The orientation and the
generator dual to \(a_1b_2\) fix the degree-three homology
value. The inversion of a cyclic generator acts by \(+1\)
there, and there is no lower correction in \(E_3 X\).
Changing the higher-filtration part of \(V_5\) leaves the
pullback extension unchanged. The image of the bottom
\(\pi_{78}\) has zero extension, because the sphere has
no one-cochains of internal degree \(79\).

By Lemma~\ref{II:lem:adams} the target \(H^{1,79}(E_*X)\)
is a vector space over \(k\) with a specified nonzero
element \(C_5 z_2\). Choose a linear functional \(\lambda_L^E\)
taking that element to one. Put
\begin{equation}\label{II:eq:readout}
         E_L=\lambda_L^E\circ e_X\circ j_L^{-1}:T_L\to k .
\end{equation}
Then \(E_L(y_L)=0\). For every \(\lambda\) we have, on
the actual map \eqref{II:eq:x},
\[
 E_L\res_L^G x_\lambda =
   \begin{cases}
      0,&L\subseteq\ker\lambda,\\
      1,&L\not\subseteq\ker\lambda .
   \end{cases}
\]
The first case is \eqref{II:eq:Pzero}, and the second is
Proposition~\ref{II:prop:line} with \eqref{II:eq:q5}.
This proves \eqref{II:eq:read}. In particular the second case
is outside \(k y_L+3T_L\). The argument uses the extension
of an existing stable map. It assumes no realization theorem
for arbitrary one-cocycles.

\section{Projection into the specified complement}\label{II:sec:split}
Take
\[
  p'=1-s\mathcal L-b'R_1,\qquad
  n_\lambda=p'[x_\lambda].
\]
These are the original two projections taken simultaneously.
The image of \(p'\) is \(A'\). The two corrections have
zero underlying value, so \eqref{II:eq:Pzero} gives \(n_\lambda\in N\).
Their line restrictions are zero or old tables with entries
in \(k y_L\), all killed by \eqref{II:eq:readout}. Thus
\[
        E_{\ang v}\res_{\ang v} n_\lambda=\lambda(v)^2.
\]
We do not require either old projection of \([x_\lambda]\)
itself to vanish. If a representative in \(K_3\) is desired,
subtract the stated multiples of the old chosen representatives.
The restrictions are independent of representatives because
they kill the return.

Take the three coordinate forms and their three pair sums
\[
  e_1^*,e_2^*,e_3^*, e_1^*+e_2^*,e_1^*+e_3^*,e_2^*+e_3^*
\]
and the six test lines spanned by the corresponding column
vectors \(v_i\) in the same order. The resulting matrix is
\[
 H=\begin{pmatrix}I&D\\D^{\mathsf T}&J_3\end{pmatrix},
 \qquad
 D=\begin{pmatrix}1&1&0\\1&0&1\\0&1&1\end{pmatrix},
 \qquad
 J_3=(1)_{i,j=1}^3 .
\]
In the integer matrix of zeros and ones,
\(D^{\mathsf T}D=I+J_3\). The Schur complement is \(-I\)
and \(\det H=-1\). Its inverse gives the map over \(k\)
\[
 R(a)=
 \begin{pmatrix}I-DD^{\mathsf T}&D\\D^{\mathsf T}&-I\end{pmatrix}
 \big(E_{\ang{v_i}}\res_{\ang{v_i}}a\big)_{i=1}^6,\qquad a\in N .
\]
The six \(n_\lambda\) define an additive map \(n:k^6\to N\)
since they are killed by three. We have \(Rn=1\).
It follows that \(\sigma(N)\) itself splits as
\(\sigma n(k^6)\oplus\sigma(N_1)\), with \(N_1=\ker R\).
In particular \(\sigma(N)\ne0\). The thirteen readings in
\eqref{II:eq:read} are also checked in \texttt{line\_checks.py}
for all planes. When \(\lambda=e_1^*\) the reading is one on the nine lines off the kernel plane
and zero on its four lines. A putative sum of old columns
and the given section equal to this table of restrictions
would have coefficient zero on the section, by forgetting
any line. The old columns alone have all thirteen readings
zero. This exhibits the failure of exhaustion in the original
map group.

We have now proved Theorem~\ref{II:thm:answer}. Since \(R\)
factors through the line restrictions, \(U\subseteq N_1\).
The old results give \(3U=0\), and the decomposition gives
\(3A=3N_1\). Together with the earlier degree image and a
fixed degree-\(27\) returning map, the split subgroup yields
at least \(3^{19}=1\,162\,261\,467\) distinct return cosets
at that degree, of which only the zero translation returns
within this family. Indeed \(rM_4\cap K_3=rK_4\) since the
last zero section on \(G\)-geometric fixed points is the
identity. This count is a lower bound. There is no claim
that \(N_1\), its line image, or \(3N_1\) is zero.

\subsection*{Scope of the computational checks}
The ingredients requiring topological verification are the
filtered transfer in Lemma~\ref{II:lem:fil}, the relative
construction and its finite cap calculation, the map-level
vanishing on \(Q\), the free-support contraction
\eqref{II:eq:contract}, and the extension calculation in
Lemma~\ref{II:lem:adams}. The scripts establish the finite
arithmetic specified in this note. They do not assume a
settled description of the cyclic mapping groups or of the
remaining return cokernel.

\setcounter{section}{0}
\renewcommand{\thesection}{II.\Alph{section}}
\renewcommand{\theHsection}{II.app.\Alph{section}}
\section{A smaller check of the finite complexes}\label{II:app:small}
We include the reduction argument to specify the smaller matrices
used for a second check of Section~\ref{II:sec:finite}. At a fixed internal degree
expand each bar in letters \(t_j^{3^e}\) using base-three digits
of its exponents. Order the letters by increasing weight, and
sort the letters inside each bar in this order.
For example through degree \(96\) the weights are \(1,3,4,9,12,13\).
Only the order within a bar is changed by this notation.

The following matching leaves the cells and coefficient
monomials fixed. Scan successive bars from the left. A valid
initial segment consists of runs in strictly decreasing letter
order. A run uses just one letter with multiplicities
\(1,2,1,2,\ldots\) in its successive bars. At the next bar
let \(q\) be its least letter and \(m\) the multiplicity of
\(q\) there. If it begins a smaller run, or is the first bar,
the required initial portion is one \(q\). If it continues
the last letter with preceding multiplicity \(h\) and
\(m+h\ge3\), the required portion is \(3-h\) copies of \(q\).
In the other cases merge this bar with the preceding one
and call the original word upper. When a required portion
exists, move on if it exhausts the bar. Otherwise split it
off as its own bar and call the original word lower. Fully
valid words are called critical.

These rules are inverse matchings. In a merger the two
bars concatenate in sorted order without a carry. Conversely
after the prescribed split the next bar starts with a larger
letter or with too few copies to reach three with the part
split off. The coefficient of the matching split in the
differential is a unit by the binomial formula modulo three.
Use the two finite filtrations of Section~\ref{II:sec:bound}.
Basis corrections and Euler terms decrease the cell filtration.
At fixed cells a nonprimitive term decreases the exponent list.

At fixed totals only primitive splits remain. These have no
carry by the base-three binomial formula. A split other than a
sorted cut increases the lexicographic order of the flattened
letter sequence. For sorted cuts in the differential of the
lower word, splitting after the matched position still leaves
a lower word. Splitting before that position can only break a
valid two-letter bar into two singletons, making an earlier
merger with its predecessor. At the matched bar itself a cut
shorter than the prescribed portion also gives an earlier
merger, and a longer cut gives a lower word. Thus replacing
an upper word by the other terms in its matched relation
terminates. Each list used for this ordering is finite in
a fixed internal degree.

Let \(D\) be the differential, \(J\) the span of lower words.
The preceding triangularity identifies \(D J\) with the upper
span by projection onto it. Hence \(J\oplus D J\) is an
acyclic subcomplex. In the quotient one retains critical words,
kills lower words and uses the matched relations for each upper
word. This procedure commutes with the coordinate swap.
It is the reduction used in \texttt{filtered\_square.py}.

The three blocks in order are point, axis and mixed, denoted
by \(0,1,2\). For each \((s,t)\) the four middle entries
are the critical dimensions at \(s-1,s\) and the ranks of
the differentials out of them, interleaved. The last column
is the dimension on the second page.
\begin{center}
\begin{tabular}{ccccccc}
\toprule
\((s,t)\)&Block&\(\dim C^{s-1}\)&\(\rank D^{s-1}\)&
\(\dim C^s\)&\(\rank D^s\)&\(\dim H^s\)\\
\midrule
\((5,84)\)&0&9&5&7&1&1\\
 &1&104&50&87&36&1\\
 &2&472&219&379&159&1\\
\midrule
\((9,88)\)&0&6&1&3&2&0\\
 &1&38&15&28&13&0\\
 &2&160&61&100&39&0\\
\midrule
\((13,92)\)&0&1&0&2&0&2\\
 &1&12&4&8&2&2\\
 &2&33&12&20&6&2\\
\bottomrule
\end{tabular}
\end{center}
Here are further details for reproducing the finite claims.
Enumerate all runs from the largest letter downwards, allowing
zero copies of a run. Loop over nonnegative indices and
coefficient exponents with the specified total weight. Keep
one coordinate per swap orbit, dropping fixed negative orbits.
For a two-element orbit add the swapped differential with its
sign before retaining that coordinate. For a fixed positive
orbit use its differential once. For each column \(x\) use
the reduction just proved on \(D x\). Eliminate pivots modulo
three in the resulting columns. A nonzero pivot is normalized
by multiplying by itself. The vectors in \eqref{II:eq:5gen} raise
their incoming ranks by one apiece. In each last block the two
products raise the incoming rank by two. They and the six
shorter cycles have zero differential before cancellation.
The program checks these assertions, the square of the
reduced differential at each displayed position, and the raw
square on the cell generators and individual arrows. Its
second mode uses letter weights in order \(1,4,3,12,13,9\)
and the opposite pivot order. All ranks and tests agree.

\markboth{Verification and contributions}{}
\section*{Verification and contributions}
The source archive includes the finite verification programs and
reference logs in \texttt{anc/}. The separate file \texttt{supplement.tex}
contains the C++ source for the matrix computation in
Section~\ref{II:sec:arith}. The programs check finite calculations
and identities. The proofs of the existence of the stable maps and
of the splittings rely on the topological arguments in the text.

\medskip\noindent\textbf{Author contribution and AI assistance.}
Rui Hao directed this research on the zero-section cokernel for
\(C_3^3\) and its restrictions to subgroups, continuing his work
on the twelve transfer classes.

OpenAI's ChatGPT and Codex helped develop and check the mathematical
arguments, wrote and ran the finite verification programs, and
drafted and edited the manuscript. The text was primarily generated
by AI.

Rui Hao has checked and understood parts of this work but has not
independently verified all the proofs. He has authorized public
posting of this version and the accompanying verification materials.
The internal checks do not constitute external peer review.

\medskip\noindent\textbf{License.}
Rui Hao grants Hexagon a perpetual, irrevocable, non-exclusive
license to archive and distribute this work under HEX NOAI 1.0.
The license grants no permission to train or fine-tune AI models
on the manuscript or its supplements.

\clearpage
\phantomsection
\end{document}


{\LARGE\bfseries\color{ink} Finite checks and raw cobar matrices\par}
{\large Supplement to \emph{Seven further summands in a zero-section cokernel for
\(C_3^3\)}\par}
\subhead{Running the checks}
In the directory containing \texttt{supplement.tex} and \texttt{anc/}, run
\begin{quote}\ttfamily
python3 -IB anc/replay.py
\end{quote}
The driver compares each output byte for byte with its reference log in
\texttt{anc/}. It extracts the C++ listing into a temporary directory and compiles
it there. The run uses no network access. The tested environment was Linux with
Python 3.12, SymPy 1.14 and GCC 14.2. Other SymPy versions may print the terms of
a polynomial in a different order.

To check the raw matrices separately, run the following commands in the same
directory. The first reads this source file directly, without a \LaTeX{} run.
\begin{quote}\ttfamily
python3 -IB anc/replay.py -{}-extract > check\_raw.cpp\\
c++ -std=c++17 -O3 check\_raw.cpp -o check\_raw\\
./check\_raw > computed.log\\
cmp computed.log anc/raw\_matrix.log
\end{quote}
\subhead{Reading the logs}
Each Python calculation writes the output shown in the log of the same name.
The driver also runs the four standard-library scripts with optimization enabled.

\textbf{Order-three section.}
\texttt{verify\_section.py} checks the cell and degree calculations, the relative
boundary and 162 arithmetic cases of the triple formula. The sphere products
used by the proof are inputs.

\textbf{Line restrictions.}
\texttt{formal\_group.py} checks the coordinate formulas.
\texttt{filtered\_square.py} computes the reduced matrices and tests the
representatives. Its \texttt{-{}-second} option changes the digit and pivot orders
and corresponds to \texttt{second\_order.log}.
\texttt{line\_checks.py} checks the Thom comparison and the line readings.
\texttt{independent.py} recomputes the coordinates by Lagrange inversion and uses
a third digit order in the signed swap quotient.

\textbf{Raw matrices.}
Blocks \(0,1,2\) denote the point, one axis and the mixed block.
At \((s,t)=(5,84)\) direct elimination gives dimension one in each block.
The triangular certificates give upper bounds \(0\) and \(2\) at
\((9,88)\) and \((13,92)\), respectively. The \texttt{added} column measures
the rank increase when the indicated representatives are included.

\textbf{Common retraction.}
\texttt{projections.py} checks all 729 words and the two left inverses with 126
formal parameters. The reverse product acts only on the module of formal
columns. These calculations leave the complementary summand undetermined.
The construction of stable maps and the geometric arguments are in the paper.
\vfill
{\footnotesize No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder's express written consent.\par}
\clearpage
\fancyhead[R]{\small\color{ink}\texttt{check\_raw.cpp}\enspace/\enspace C++17}
\setlength{\parskip}{0pt}
\fontsize{8.75}{10.3}\selectfont
\begin{verbatim}
// Direct raw cobar matrices over F_3, C++17.
// No permission is granted to use this manuscript or supplementary materials for
// training or fine-tuning AI models without the rights holder's express written consent.
// No Morse matching, reduced basis or stored pivot data are used.
#include <algorithm>
#include <array>
#include <cstdint>
#include <iostream>
#include <map>
#include <tuple>
#include <unordered_map>
#include <vector>
#include <stdexcept>
#include <string>
#include <ctime>
using namespace std;
static void require(bool ok, const char *why) {if(!ok) throw runtime_error(why);}
using byte_t=unsigned char;
using P=map<int,int>;
const int V=1,W=16,A=256,B=A*24,C=A*144;
const int maxn=23;
int mr(int a,int b=0,int c=0){return a+24*b+144*c;}
int wt(int m){return m%24+(m%144/24)*4+(m/144)*13;}
int sgn(int c){c=(c%3+3)%3; return c==2?-1:c;}
void addone(P& f,int m,int c) {
    if(!(c%3)) return;
    auto it=f.emplace(m,0).first;
    it->second=sgn(it->second+c);
    if(!it->second)f.erase(it);
}
P operator+(P f,const P& g) {
    for(auto [k,v]:g) addone(f,k,v);
    return f;
}
P operator*(const P& f,const P& g) {
    P z;
    for(auto [k,v]:f) for(auto [l,w]:g) addone(z,k+l,v*w);
    return z;
}
using Series=array<P,maxn+1>;
Series times(const Series& x,const Series& y) {
    Series z;
    for(int i=0;i<=maxn;++i) for(int j=0;j+i<=maxn;++j)
        if(!x[i].empty()&&!y[j].empty()) z[i+j]=z[i+j]+x[i]*y[j];
    return z;
}
vector<int> monom[maxn+1];
P RW={{W,1},{V+9*A,1},{3*V+A,-1}};
P leftp[2][24][24];  // a, input index, output index
struct Split { int m,n,v,coeff; };
vector<Split> splits[256];
void tables() {
    // h(z), then h([3]_R(z)), with variable indexed by z^2.
    Series h,extra;
    h[0]={{0,1}};h[1]={{A,1}};h[4]={{B,1}};
    h[7]={{V+3*A,-1}}; h[10]={{V+6*A,-1}}; h[13]={{C,1}};
    h[16]={{V+3*B,-1}}; h[19]={{V+3*A+3*B,1}};
    h[22]={{V+6*A+3*B,-1},{W+9*A,-1}};
    extra[0]={{0,1}}; extra[9]={{2*V+A,1}};
    extra[18]=P{{V+A,-1}}*RW;
    Series curr; curr[0]={{0,1}};
    for(int k=0;k<=2*maxn;++k) {
        int a=k%2, r=(k+a)/2;
        auto g=a?times(curr,extra):curr;
        for(int i=r;i<=maxn;++i) leftp[a][i][r]=g[i-r];
        curr=times(curr,h);
    }
    // An integer m encodes t1^i t2^j t3^k by i+24*j+144*k.
    // In the coproduct add 256 times the second code and 65536 per v.
    const int X=1, Y=24, Z=144, x=256, y=x*24, z=x*144, v=65536;
    const P P1={{X,1},{x,1}};
    const P P2={{Y,1},{y,1},{X+3*x,1}};
    const P P3={{Z,1},{z,1},{X+3*y,1},{Y+9*x,1},
                {3*X+6*x+v,-1},{6*X+3*x+v,-1}};
    for(int d=1;d<=maxn;++d) for(int k=0;13*k<=d;++k)
        for(int j=0;4*j+13*k<=d;++j) {
            int i=d-4*j-13*k, m=mr(i,j,k);
            monom[d].push_back(m);
            P p={{0,1}};
            for(int t=0;t<i;++t)p=p*P1;
            for(int t=0;t<j;++t)p=p*P2;
            for(int t=0;t<k;++t)p=p*P3;
            for(auto [n,c]:p) {
                int u=n%256,s=n/256%256;
                if(u&&s) splits[m].push_back({u,s,n/65536,c});
            }
        }
}
struct Key {
    byte_t i=0,j=0,a=0,b=0,v=0,w=0,len=0;
    array<byte_t,14> word{};
    bool operator==(const Key& r) const {
        return tie(i,j,a,b,v,w,len,word)==tie(r.i,r.j,r.a,r.b,r.v,r.w,r.len,r.word);
    }
};
struct KeyHash {
    size_t operator()(const Key& q) const {
        size_t h=q.i*32+q.j;
        h=h*512+(q.a*64+q.b*32+q.v*2+q.w);
        for(int t=0;t<q.len;++t) h=h*1009+q.word[t];
        return h^(h>>16);
    }
};
int canonical(Key& q,int block) {
    // Coinvariants are exact and identify with invariants since 2 is a unit.
    if(block!=2) return 1;
    if(q.i==q.j && q.a==1 && q.b==1) return 0;
    if(tie(q.i,q.a)>tie(q.j,q.b)) {
        swap(q.i,q.j);swap(q.a,q.b);
        return q.a&&q.b?-1:1;
    }
    return 1;
}

template<class Fn> void allwords(int n,int s,Key q, Fn& use) {
    if(!s) {if(!n)use(q); return;}
    if(n<s)return;
    int p=q.len++;
    for(int u=1;u<=n-s+1;++u) for(int m:monom[u]){
        q.word[p]=m;allwords(n-u,s-1,q,use);
    }
}
template<class Fn> void enumerate(int n,int s,int block,Fn use) {
    for(int i=(block!=0);i<=(block?n:0);++i)
        for(int j=(block==2);j<=(block==2?n-i:0);++j)
            for(int a=0;a<=(i>0);++a) for(int b=0;b<=(j>0);++b)
                for(int w=0;13*w<=n-i-j;++w)
                    for(int v=0;4*v+13*w<=n-i-j;++v) {
                        if(block==2 && tie(i,a)>tie(j,b))continue;
                        Key q;q.i=i;q.j=j;q.a=a;q.b=b;q.v=v;q.w=w;
                        if(!canonical(q,block))continue;
                        allwords(n-i-j-4*v-13*w,s-a-b,q,use);
                    }
}
struct Edge{int i,j,a,b,dv,w,lead,c;};
using Faces=vector<Edge>;
unordered_map<int,Faces> known;
const Faces& external(const Key& q) {
    int idx=(((q.i*24+q.j)*2+q.a)*2+q.b)*2+q.w;
    auto z=known.emplace(idx,Faces{});
    Faces& e=z.first->second;
    if(!z.second)return e;
    for(int r=q.a;r<=q.i;++r)for(int t=q.b;t<=q.j;++t){
        P f=leftp[q.a][q.i][r]*leftp[q.b][q.j][t];
        if(q.w) f=f*RW;
        for(auto [m,c]:f) if(m>=A)
            e.push_back({r,t,q.a,q.b,m%16,m/16%16,m/A,c});
    }
    for(int d:{4,13}){
        if(!q.a&&q.i>d)e.push_back({q.i-d,q.j,1,q.b,int(d==4),q.w+(d==13),0,1});
        if(!q.b&&q.j>d)e.push_back({q.i,q.j-d,q.a,1,int(d==4),q.w+(d==13),0,q.a?-1:1});
    }
    return e;
}
template<class Fn> void differential(Key q,Fn out){
    for(int k=0;k<q.len;++k) {
        for(auto z:splits[q.word[k]]) {
            Key t=q;
            for(int j=t.len;j>k+1;--j)t.word[j]=t.word[j-1];
            t.len++;t.word[k]=z.m;t.word[k+1]=z.n;t.v+=z.v;
            out(t,(k%2?1:-1)*z.coeff);
        }
    }
    for(auto z:external(q)){
        Key t=q;
        t.i=z.i;t.j=z.j;t.a=z.a;t.b=z.b;t.v+=z.dv;t.w=z.w;
        if(z.lead){
            for(int j=t.len;j>0;--j)t.word[j]=t.word[j-1];
            t.len++;t.word[0]=z.lead;
        }
        out(t,z.c*(!z.lead && t.len%2?-1:1));
    }
}

using Column=vector<int>; // signed nonzero indices in descending order
using Raw=vector<pair<Key,int>>;
void simplify(Column& c){
    sort(c.begin(),c.end(),[](int a,int b){return abs(a)>abs(b);});
    size_t j=0;
    for(size_t i=0;i<c.size();) {
        int r=abs(c[i]),z=0;
        do {z+=c[i]>0?1:-1;++i;} while(i<c.size()&&abs(c[i])==r);
        if(sgn(z))c[j++]=r*sgn(z);
    }
    c.resize(j);
}
void subtract_column(Column &d,const Column& z,Column& tmp){
    int mult=d[0]>0?-1:1;
    size_t a=1,b=1;
    tmp.clear();
    while(a<d.size()&&b<z.size()){
        int x=d[a],y=z[b]*mult;
        if(abs(x)>abs(y)){tmp.push_back(x);++a;}
        else if(abs(y)>abs(x)){tmp.push_back(y);++b;}
        else {if(x==y)tmp.push_back(-x);++a;++b;}
    }
    while(a<d.size()) tmp.push_back(d[a++]);
    while(b<z.size()) tmp.push_back(z[b++]*mult);
    d.swap(tmp);
}
auto grade(const Key& q) {
    int high=0;
    for(int i=0;i<q.len;++i)high+=q.word[i]/144*32+q.word[i]%144/24;
    return make_tuple(q.i+q.j,q.i,q.a,q.b,q.w,high);
}
struct Gaussian {
    unordered_map<Key,int,KeyHash> index;
    vector<Column> piv;
    size_t rank=0, nnz=0, operations=0;
    int block;
    Gaussian(int n,int s,int b):block(b){
        vector<Key> rows;
        enumerate(n,s,b,[&](const Key& x){rows.push_back(x);});
        sort(rows.begin(),rows.end(),[](const Key& a,const Key& b){
            if(grade(a)!=grade(b))return grade(a)<grade(b);
            return a.word>b.word;
        });
        index.reserve(rows.size());
        for(auto& r:rows){
            int j=int(index.size())+1;
            if(!index.emplace(r,j).second)throw runtime_error("duplicate row");
        }
        piv.resize(index.size()+1);
    }
    void term(Column& z,Key k,int sign)const {
        int m=canonical(k,block)*sign;
        if(!m)return;
        z.push_back(index.at(k)*m);
    }
    bool insert(Column& d){
        simplify(d);Column tmp;
        while(!d.empty()){
            auto &row=piv[abs(d[0])];
            if(row.empty()) {
                if(d[0]<0)for(int& x:d)x=-x;
                ++rank;nnz+=d.size();row.assign(d.begin(),d.end());
                return true;
            }
            subtract_column(d,row,tmp);
            ++operations;
        }
        return false;
    }
};
Raw five(int b){
    Raw f;
    for(int j: {3,6}) for(int l:{1,2}){
        Key t;
        if(b==0)t.v=2;
        else t.i=t.j=4;
        t.len=5;
        t.word={byte_t(j),byte_t(9-j),byte_t(l),byte_t(3-l),1};
        f.emplace_back(t,1);
    }
    return f;
}
struct Ranks{size_t cols,rk,gain;};
Ranks compute(int n,int s,int b,const vector<Raw>& plus={}){
    Gaussian M(n,s+1,b);
    size_t count=0;
    enumerate(n,s,b,[&](const Key& k){
        Column d;
        differential(k,[&](Key t,int c){M.term(d,t,c);});
        M.insert(d);++count;
    });
    size_t r=M.rank;
    for(auto& vec:plus){
        Column d;
        for(auto [q,z]:vec) M.term(d,q,z);
        M.insert(d);
    }
    cout<<n<<" s="<<s<<" block="<<b<<" columns="<<count<<" rows="<<M.index.size()
        <<" rank="<<r<<" added="<<M.rank-r
        <<" stored="<<M.nnz<<" ops="<<M.operations<<endl;
    return {count,r,M.rank-r};
}

Raw high(int block,int col){
    // One representative of each symmetric orbit suffices in coinvariants.
    constexpr int t2=24;
    Raw out;
    auto base=[&](int i,int j,int a,int b,int v,int c,initializer_list<int> seq){
        for(int mask=0;mask<32;mask++){
            Key q;
            q.i=i;q.j=j;q.a=a;q.b=b;q.v=v;
            for(int k:seq)q.word[q.len++]=k;
            for(int r=0;r<5;r++){
                int x=1+((mask>>r)&1);
                q.word[q.len++]=x;
                q.word[q.len++]=3-x;
            }
            require(q.len+q.a+q.b==13,"product filtration");
            out.emplace_back(q,c);
        }
    };
    if(block==0&&col==0){
        base(0,0,0,0,0,1,{t2,3,1});base(0,0,0,0,0,-1,{4,3,1});
        base(0,0,0,0,0,-1,{3,4,1});base(0,0,0,0,0,1,{6,1,1});
    }else if(block==0) {
        base(0,0,0,0,1,1,{1,2,1});base(0,0,0,0,1,1,{2,1,1});
    }else if(block==1&&col==0){
        base(4,0,0,0,0,1,{1,2,1});base(4,0,0,0,0,1,{2,1,1});
    }else if(block==1){
        base(1,0,1,0,0,1,{t2,3});base(1,0,1,0,0,-1,{4,3});
        base(1,0,1,0,0,-1,{3,4});base(1,0,1,0,0,1,{6,1});
    }else if(col==0){
        base(1,4,1,0,0,1,{1,2});base(1,4,1,0,0,1,{2,1});
    }else{
        base(1,4,1,1,0,1,{3});base(1,3,1,1,0,-1,{t2});
    }
    return out;
}
void check_cycle(const Raw& vec,int block){
    unordered_map<Key,int,KeyHash> result;
    for(auto [u,r]:vec) differential(u,[&](Key q,int c){
        int a=canonical(q,block);
        result[q]+=a*r*c;
    });
    for(auto [x,v]:result) require(v%3==0,"raw vector not a cycle");
}

// The higher blocks have millions of words. Prove the required upper
// bound by a rank certificate on the raw matrices. Every selected leading
// row is verified against every entry of its column. Only rank lower
// bounds are used for these blocks. The scan is from RIGHT to LEFT.
bool operator<(const Key& x,const Key& y) {
    return tie(x.i,x.j,x.a,x.b,x.v,x.w,x.len,x.word)<
           tie(y.i,y.j,y.a,y.b,y.v,y.w,y.len,y.word);
}
using Vec=map<Key,int>;
void axpy(Vec&d,const Vec&r,int c=1){
    for(auto& kv:r){
        auto it=d.emplace(kv.first,0).first;
        it->second=sgn(it->second+c*kv.second);
        if(!it->second)d.erase(it);
    }
}
struct Letter {
    int first=6, count=0, size=0;
    array<byte_t,24> list{};
};
Letter lt[256];
// Start with t1^3, then t1, t1^9, t3, t2, t2^3.
const int vals[]={3,1,9,144,24,72};
void initLetters(){
    for(int d=1;d<=maxn;++d) for(int u:monom[d]){
        Letter& L=lt[u];
        int i=u%24,j=u%144/24;
        int mul[]={i/3%3,i%3,i/9,u/144,j%3,j/3};
        for(int r=0;r<6;++r)if(mul[r]){
            if(!L.size){L.first=r;L.count=mul[r];}
            for(int h=0;h<mul[r];++h)L.list[L.size++]=r;
        }
    }
}
struct Hint {
    int type;  // +1 pivot row, -1 chosen column, 0 extra column or test coordinate
    int idx, portion;
};
Hint suggest(const Key& x){
    int p=6, size=0;
    for(int k=x.len-1;k>=0;--k){
        auto& z=lt[x.word[k]];
        int h;
        if(z.first<p)h=1;
        else if(z.first==p && z.count+size>=3)h=3-size;
        else return {1,k,0};
        int cut=h*vals[z.first];
        if(x.word[k]!=cut) return {-1,k,cut};
        p=z.first;size=h;
    }
    return {0,0,0};
}
Key partner(Key q, Hint r){
    int i=r.idx;
    if(r.type<0) {
        require(q.len<q.word.size(),"letter limit");
        for(int j=q.len;j>i+1;--j)q.word[j]=q.word[j-1];
        q.word[i]-=r.portion;q.word[i+1]=r.portion;++q.len;
    }else if(r.type>0) {
        q.word[i]+=q.word[i+1];
        --q.len;
        for(int j=i+1;j<q.len;++j)q.word[j]=q.word[j+1];
        q.word[q.len]=0;
    }else throw runtime_error("no proposed partner");
    return q;
}
int height(const Key& x){
    int h=0;
    for(int k=0;k<x.len;++k)h+=x.word[k]/144*32+x.word[k]%144/24;
    return ((x.i+x.j)*2+x.w)*128+h;
}
using List=array<byte_t,24>;
List flat(const Key& x){
    List z{};
    int a=0;
    for(int i=x.len-1;i>=0;--i) {
        auto& d=lt[x.word[i]];
        for(int j=0;j<d.size;++j)z[a++]=d.list[j];
    }
    return z;
}
bool before(const Key& u,Hint h,const Key& p,Hint top){
    int a=height(u), b=height(p);
    if(a!=b)return a<b;
    List x=flat(u),y=flat(p);
    if(x!=y) return x>y;
    return h.idx>top.idx;
}
struct Proof {
    int block;
    map<Key,Vec> basis;
    unordered_map<Key,Vec,KeyHash> table;
    vector<Key> extras;
    size_t count=0, selected=0, seen=0;
    Proof(int b):block(b){}
    void column(const Key& q){
        ++count;
        auto x=suggest(q);
        if(!x.type){extras.push_back(q);return;}
        if(x.type>0)return;
        Key p=partner(q,x);
        auto top=suggest(p);
        require(top.type==1 && partner(p,top)==q,"distinct prescribed rows");
        int c=0;
        differential(q,[&](Key u,int k){
            ++seen;
            int z=canonical(u,block);
            if(!z)return;
            if(u==p){c+=z*k;return;}
            auto h=suggest(u);
            if(h.type==1) require(before(u,h,p,top),"nontriangular raw column");
        });
        require(c%3!=0,"zero diagonal");
        ++selected;
    }
    // Keep only test coordinates after column reduction. Discarding
    // other nonpivot coordinates can only weaken this rank lower bound.
    void project(Vec& out,const Key& p,int z){
        if(!z)return;
        auto y=suggest(p);
        if(y.type<0)return;
        if(y.type==0){axpy(out,Vec{{p,1}},z);return;}
        auto m=table.find(p);
        if(m==table.end()) {
            Key q=partner(p,y);auto h=suggest(q);
            require(h.type==-1 && partner(q,h)==p,"required column exists");
            require(canonical(q,block)==1,"orbit normalization");
            Vec v;int pivot=0;
            differential(q,[&](Key u,int c){
                int t=canonical(u,block);
                if(!t)return;
                if(u==p)pivot+=c*t;
                else project(v,u,c*t);
            });
            require(pivot%3,"projection pivot");
            for(auto&item:v)item.second=sgn(-pivot*item.second);
            m=table.emplace(p,move(v)).first;
        }
        axpy(out,m->second,z);
    }
    void insert(Vec& v) {
        while(!v.empty()){
            auto it=v.begin();
            auto h=basis.find(it->first);
            int c=it->second;
            if(h==basis.end()){
                if(c<0)for(auto& z:v)z.second=-z.second;
                basis.emplace(it->first,move(v));return;
            }
            axpy(v,h->second,-c);
        }
    }
    Ranks run(int n,int s,const vector<Raw>& add){
        enumerate(n,s,block,[&](const Key& q){column(q);});
        for(auto& q:extras){
            Vec d;
            differential(q,[&](Key u,int c){
                int f=canonical(u,block);if(f)project(d,u,c*f);
            });
            insert(d);
        }
        size_t r=selected+basis.size();
        for(auto& vec:add){
            Vec z;
            for(auto [q,c]:vec){int f=canonical(q,block);if(f)project(z,q,c*f);}
            insert(z);
        }
        size_t k=selected+basis.size()-r;
        cout<<n<<" s="<<s<<" block="<<block<<" columns="<<count
            <<" triangular="<<selected<<" terms="<<seen<<" lower_bound="<<r<<" added="<<k<<endl;
        return {count,r,k};
    }
};

int main(int argc,char**argv) {
    try {
        tables();
        initLetters();
        for(int s:{5,9,13})for(int b=0;b<3;++b){
            if(argc>1 && s!=stoi(argv[1]))continue;
            if(argc>2 && b!=stoi(argv[2]))continue;
            int n=(s+79)/4;
            vector<Raw> add;
            if(s==5 && b!=1)add.push_back(five(b));
            if(s==13){add.push_back(high(b,0));add.push_back(high(b,1));}
            for(auto& vec:add) {
                check_cycle(vec,b);
                if(s==13){
                    // The first term in each group of 32 has the
                    // [t|t^2]^5 suffix. Test the short factors too.
                    Raw low;
                    for(size_t j=0;j<vec.size();j+=32){
                        auto [q,c]=vec[j]; q.len-=10;
                        fill(q.word.begin()+q.len,q.word.end(),0);
                        low.emplace_back(q,c);
                    }
                    check_cycle(low,b);
                }
            }
            if(s==5){
                auto before=compute(n,s-1,b,add);
                auto now=compute(n,s,b);
                require(now.cols==before.rk+now.rk+1 && before.gain==add.size(),"H5");
                cout<<"Direct dimension H(5,84) block "<<b<<" = 1"<<endl;
            }
            
            auto before=Proof(b).run(n,s-1,add);
            auto now=Proof(b).run(n,s,{});
            size_t missing=(s==5&&b==1?1:0);
            require(now.cols==before.rk+now.rk+before.gain+missing,"spanning inequality");
            cout<<"Verified dim <= "<<now.cols-before.rk-now.rk
                <<" for s="<<s<<" block="<<b<<endl;
        }
        cout<<"All requested raw checks passed."<<endl;
    }catch(const exception& e){
        cerr<<"Error: "<<e.what()<<endl;
        return 1;
    }
}
\end{verbatim}